\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Simultaneous traces in reduced group algebras and the Baum--Connes map},
  pdfauthor={Qingyun Zeng},
  pdfsubject={Simultaneous traces and reduced assembly},
  pdfkeywords={Reduced group C*-algebras, canonical trace, Baum--Connes map},
  pdflang={en}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{defn}[thm]{Definition}
\newtheorem{assumption}[thm]{Assumption}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\makeatletter
\AddToHook{env/enumerate/before}{\if@inlabel\leavevmode\fi}
\makeatother

\newcommand{\C}{{\mathbb{C}}}
\newcommand{\R}{{\mathbb{R}}}
\newcommand{\Q}{{\mathbb{Q}}}
\newcommand{\Z}{{\mathbb{Z}}}
\newcommand{\N}{{\mathbb{N}}}
\newcommand{\F}{{\mathbb{F}}}
\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\coker}{{\operatorname{Coker}}}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\Cay}{\operatorname{Cay}}

\newcommand{\pr}{\operatorname{pr}}
\newcommand{\TildeX}{\widehat X}
\newcommand{\EG}{\underline E}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}

\makeatletter
\renewcommand{\l@part}{\@tocline{-1}{4pt}{0pt}{}{\bfseries}}
\makeatother

\begin{document}

\title[Simultaneous traces and the Baum--Connes map]
{Simultaneous traces in reduced group algebras\\
and the Baum--Connes map}

\author{Qingyun Zeng}
\address{Department of Mathematics,
  University of Pennsylvania, Philadelphia, PA 19104}
\email{qze@math.upenn.edu}
\thanks{AI tools helped develop the constructions, draft and check proofs, and edit the exposition.}

\date{December 18, 2026}

\begin{abstract}
For each sequence \((t_j)_{j\ge 1}\) in \([0,1]\) we construct a
two-generated discrete group \(G\) and commuting positive elements
\(T_j\) of the rational group ring \(\mathbb Q[G]\). In \(C_r^*(G)\)
they have norm at most \(12\) and a common spectral gap above zero.
Their kernel projections are independent for the canonical trace
and have traces \(t_j\). For \(t_j<1\), the support sizes and least
common denominators of the \(T_j\) have optimal order
\((1-t_j)^{-1}\) under this norm bound. We also realize every
full-support Borel probability measure on a compact metrizable
space by a trace-preserving embedding of its algebra of continuous
functions into the reduced algebra of a two-generated group.
Assuming rationality of the trace on the assembly image, we obtain
a two-generated group whose degree-zero reduced Baum--Connes map
has rational cokernel of countably infinite dimension.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\begingroup
\fontsize{9.5}{11.3}\selectfont
\tableofcontents
\endgroup
\setcounter{tocdepth}{2}
\newpage

\part{Introduction}
\label{part:introduction}
\section{The simultaneous trace problem}
\label{sec:introduction}

Which sequences of real numbers occur as the traces of projections
in a single reduced group \(C^*\)-algebra? For a fixed countable
group \(G\), the trace range on projections is countable. If the
group may depend on the sequence, every sequence in \([0,1]\)
occurs. We can take \(G\) generated by two elements and arrange
that the trace of every finite product of distinct coordinates
is the product of their traces.

The construction of \cite{OpenAI26} gives a projection of
irrational trace. Yu realizes each prescribed value in \((0,1)\)
in a finitely generated group depending on that value
\cite[Theorem~1.1]{Yu26}. To realize individual traces simultaneously,
one can take the restricted direct sum of the groups and use the
Higman--Neumann--Neumann embedding theorem \cite{HNN49}.
The projections lie in different coordinates, giving independence.
Theorem~\ref{thm:simultaneous} gives simultaneous
control of the operators defining the projections. Each operator
has rational coefficients. A single norm bound and a single
positive spectral gap work for the whole sequence. We also
determine the order of growth of the smallest possible support
size and denominator as the trace approaches one.

To illustrate the distinction, let us first consider the following
two examples. Throughout the paper \(G\) denotes a discrete group,
\(C_r^*(G)\) is the norm closure of \(\C[G]\) in the left regular
representation, and
\[
 \tau_G(a)=\langle a\delta_1,\delta_1\rangle
\]
is its canonical trace.

\begin{example}[Finite subgroups]
\label{ex:average}
Let \(F\) be a finite subgroup of \(G\). The average
\(e_F=\abs F^{-1}\sum_{g\in F}g\) is a projection in \(\Q[G]\)
and has trace \(1/\abs F\). Its kernel projection \(1-e_F\) has
trace \(1-1/\abs F\). All these operators have the same gap
above zero even when the orders of the subgroups are unbounded.
The number of terms and the common denominator of the average,
however, both grow with the order.
\end{example}

\begin{example}[A sequence of products]
\label{ex:products}
Suppose a projection \(b\in C_r^*(H)\) has trace \(s\). In the
reduced algebra of \(\bigoplus_{j\ge1}H\), let \(b_j\) denote
its copy in the \(j\)-th coordinate. Then
\[
  b_1\ge b_1b_2\ge b_1b_2b_3\ge\cdots,\qquad
  \tau(b_1\cdots b_n)=s^n .
\]
This follows by taking the tensor product of the regular
representations of the first \(n\) factors. If \(s\) is
transcendental, these traces are linearly independent over
\(\Q\) even modulo \(\Q\).
\end{example}

\section{Traces of assembled classes}
\label{sec:motivations}

For a positive element \(T\in\C[G]\) the orthogonal projection onto
its kernel on \(\ell^2(G)\) belongs to the group von Neumann algebra.
In order to obtain a class in \(K_0(C_r^*(G))\) from this projection,
one must show that it belongs to the reduced group algebra. This holds
if zero is isolated in the spectrum. We will arrange such a gap for
a family of operators constructed from finite graphs.

Our interest in the trace of the projection comes from the
following restriction on the analytic index.
\begin{assumption}[Trace of the assembly image]
\label{hyp:trace}
Let \(G\) be a countable discrete group. For the reduced assembly
map with trivial complex coefficients
\[
 \mu_0^G:K_0^G(\EG G)\longrightarrow K_0(C_r^*(G))
\]
one has \(\tau_{G,*}(\im\mu_0^G)\subseteq\Q\), where
\(\tau_G(a)=\langle a\delta_1,\delta_1\rangle\).
\end{assumption}

Here \(\EG G\) is the universal space for proper actions. We take
equivariant \(K\)-homology with \(G\)-compact supports as in
\cite{BCH94}. The pairing \(\tau_{G,*}\) uses
\(\Tr_n\otimes\tau_G\) on \(M_n(C_r^*(G))\), with \(\Tr_n\)
the sum of the diagonal entries. Traciality makes this pairing invariant
under equivalence of projections, and adjoining a zero block does not
change its value. Assumption~\ref{hyp:trace} is the consequence of
L\"uck's trace theorem \cite[Theorem~0.3]{Luck02} used in
\cite[\S9.1, (9.4)]{Yu26}: evaluating the localized composite on
\(1\otimes x\) puts the trace of an integral assembly class in
\[
 \Z[1/\abs{F}:F\le G\ \text{finite}]\subseteq\Q .
\]
In particular no torsion-free hypothesis on \(G\) is imposed.

Thus we have the following commutative diagram:
\[
\begin{array}{ccc}
 K_0^G(\EG G) &\xrightarrow{\ \mu_0^G\ }& K_0(C_r^*(G))\\
 \big\downarrow{\scriptstyle \tau_{G,*}\circ\mu_0^G} &&
 \big\downarrow{\scriptstyle \tau_{G,*}}\\
 \Q &\lhook\joinrel\longrightarrow& \R
\end{array}
\]
An irrational
trace therefore detects a missing class. Example~\ref{ex:products}
suggests how to produce infinitely many such classes in the same
algebra. For this application it will be useful to have a trace
which is transcendental.

\section{Main results}
\label{sec:summary}

For \(T=\sum_{g\in G}a_g g\) in the group ring let
\(\supp T=\{g:a_g\ne0\}\). We measure support by its cardinality,
without a bound on word lengths. Positivity and spectrum always
refer to the reduced algebra. For rational coefficients let
\(\operatorname{den}(T)\) be the least positive integer clearing
all their denominators.

\begin{theorem}
\label{thm:simultaneous}
There are absolute constants \(\epsilon_*>0\) and \(D<\infty\)
with the following property. Given any sequence
\((t_j)_{j\ge1}\) in \([0,1]\), there are a two-generated discrete
group \(G\) and pairwise commuting self-adjoint elements
\(T_j\in\Q[G]\) such that
\begin{equation}
\label{eq:uniform-spectrum}
 \spec(T_j)\subseteq\{0\}\cup[\epsilon_*,12],\qquad
 b_j=\one_{\{0\}}(T_j)\in C_r^*(G),\qquad \tau_G(b_j)=t_j .
\end{equation}
For disjoint finite sets \(E,F\subseteq\N\) one has
\begin{equation}
\label{eq:product-law}
 \tau_G\left(\prod_{j\in E}b_j\prod_{j\in F}(1-b_j)\right)
 =\prod_{j\in E}t_j\prod_{j\in F}(1-t_j).
\end{equation}
For \(t_j<1\) the operators can be chosen with
\begin{equation}
\label{eq:sharp-support}
 \frac1{1-t_j}\le\abs{\supp T_j}\le\frac D{1-t_j}.
\end{equation}
The lower bound holds for every nonzero element of any complex
group ring with kernel trace \(t_j\).
With the same choice of operators one has
\begin{equation}
\label{eq:sharp-den}
 \frac{1}{12(1-t_j)}
 \le \operatorname{den}(T_j)\le \frac{D}{1-t_j},
 \qquad t_j<1.
\end{equation}
Here the lower bound applies to any nonzero positive element
of the rational group ring of norm at most \(12\).
\end{theorem}

In \eqref{eq:uniform-spectrum} the operators themselves have rational
coefficients. This is different from asserting that a projection
in the completion belongs to the rational group ring. The lower bound in
\eqref{eq:sharp-den} rules out a fixed common denominator for a
sequence of interior values tending to one.
The two endpoints occur, for example, with \(T_j=I\) and \(T_j=0\)
respectively.

A second application of independence is to replace the product
probabilities in \eqref{eq:product-law} by conditional probabilities.
For instance, if a clopen set has mass \(a>0\) and one of its
two pieces has mass \(b\), we split its projection by an independent
projection of trace \(b/a\). Iterating this procedure and passing
to a compact space of branches gives the following result.

\begin{theorem}
\label{thm:measures}
Let \(X\) be a compact metrizable space and let \(\nu\) be a Borel
probability measure of full support. For some two-generated discrete
group \(G\) there is a unital injective \(*\)-homomorphism
\[
 \iota:C(X)\longrightarrow C_r^*(G),\qquad
 \tau_G(\iota(f))=\int_X f\,d\nu .
\]
For each clopen \(U\subseteq X\), \(\iota(\one_U)\) is the spectral
projection above \(1/2\) of a positive contraction in \(\Q[G]\)
whose spectrum is contained in \([0,1/4]\cup[3/4,1]\).
\end{theorem}

For the application to the Baum--Connes map we give a sparse
version of the scalar construction of \cite{OpenAI26}. It uses
the two coloring arguments of \cite[\S3]{Yu26}. In particular,
one can impose a growth condition on the dimensions of the finite
codes before choosing the labels.

\begin{theorem}
\label{thm:scalar}
There are a finitely generated group \(H=V\rtimes\Gamma\), a prime \(p>2\), and a self-adjoint element
\(T\in\C[H]\) with
\[
 \spec_{C_r^*(H)}(T)\subseteq
 \{0\}\cup[1/19{,}200{,}000{,}000,12].
\]
The kernel projection \(b\in C_r^*(H)\) satisfies
\begin{equation}
\label{eq:scalar-result}
 \tau_H(b)=s=\sum_{i\ge1}p^{-k_i},
 \qquad k_{i+1}>(i+1)k_i .
\end{equation}
In particular \(s\) is a Liouville number.
Under Assumption~\ref{hyp:trace}, the class of \(b\) has infinite
order modulo \(\im\mu_0^H\), and
\([b]\otimes1\notin\im(\mu_0^H\otimes_{\Z}\Q)\).
\end{theorem}

To obtain a uniform gap we use one geometric estimate twice: overlapping relators impose no extra relations
on the coordinates of a single copy, and the same estimate controls the
cycles of the graph outside the kernel components.

Write
\[
 \mathcal D(G)=\coker(\mu_0^G\otimes_{\Z}\Q).
\]
The trace composed with reduction modulo \(\Q\) defines a linear
map \(\mathcal D(G)\to\R/\Q\) under Assumption~\ref{hyp:trace}.
One transcendental trace gives more than a nonzero element of this
space.

\begin{theorem}
\label{thm:rank}
Under Assumption~\ref{hyp:trace} there is a two-generated
discrete group \(G\) with
\[
 \dim_{\Q}\mathcal D(G)=\aleph_0 .
\]
In fact one can choose a decreasing sequence of commuting projections
in \(C_r^*(G)\), with traces \(s,s^2,s^3,\ldots\) for the same
\(s\) as in Theorem~\ref{thm:scalar}, whose classes are linearly
independent in \(\mathcal D(G)\).
\end{theorem}

The last assertion of Theorem~\ref{thm:rank} concerns the
assembly map of the ambient group itself. We do not use injectivity
on \(K\)-theory under subgroup inclusions. The products have traces
\(s^j\). No nontrivial finite rational combination of these numbers
is rational, which proves independence once the products are
realized in a single group.

\section{Proof strategy}
\label{sec:organization}

\textbf{Part~2} gives the graph constructions. We first prove
by a permutation argument that suitable expanders exist at every
sufficiently large order. We then label a sparse family of these
graphs. A lifted-path argument separates the vertices of each
graph in the group defined by its closed walks. We prove a
uniform thinness estimate on the coned graph and use it to
control all the relevant overlaps with a single copy at once.

In \textbf{Part~3} we construct the semidirect product and the
operator of Theorem~\ref{thm:scalar}. The proof of the spectral
estimate uses the cycle spaces of the labelled graphs. We then
calculate the trace of the kernel projection.

In \textbf{Part~4} we pass to a two-generated group and prove
Theorem~\ref{thm:rank}. In order to prove
Theorem~\ref{thm:simultaneous} we allow repeated girths, use binary
vector spaces as coordinates and introduce a finite abelian factor.
Finally we prove Theorem~\ref{thm:measures} and describe the
classes detected by locally constant functions.

\part{Labelled graphs and their overlaps}
\section{A graph at every sufficiently large order}
\label{sec:finite-graphs}

The scalar example requires a sequence of expanders of large
girth. For the prescription of binary digits we will want one
graph of order \(2k\) for every sufficiently large \(k\).
In \cite[\S5.1]{Yu26} the orders are obtained from the
Ramanujan graphs of \cite{LPS88} and primes in an arithmetic
progression. We give a finite probability argument for the
weaker numerical gap needed here.

\begin{prop}
\label{prop:finite-graphs}
For every sufficiently large integer \(n\) there is a connected
simple \(6\)-regular graph on \(n\) vertices, of girth \(\sigma\),
such that
\begin{equation}
\label{eq:expander-input}
 n\le 6^{2\sigma},\qquad
 6I-\Adj\ge\frac1{120{,}000}I
 \quad\text{off the constants}.
\end{equation}
For any vertex set \(B\), its unoriented edge boundary satisfies
\(\abs{\partial B}\ge\frac1{100}\min(\abs B,n-\abs B)\).
\end{prop}

\subsection{Conditioning permutations}

Let \(\pi_1,\pi_2,\pi_3\) be independent uniform permutations of
\(\{1,\ldots,n\}\). A prescription \(A\) fixes, for each color
\(j\), a partial injection \(\pi_j(x)=y\). Write \(V(A)\) for
the union of all the sources and targets. For a finite indexed
family \((E_i)\) of prescriptions let \(N(A)\) consist of those
indices for which \(V(E_i)\) meets \(V(A)\). Write
\(N_i=N(E_i)\setminus\{i\}\) and \(D_J=\bigcap_{j\in J} E_j^c\).

\begin{lem}
\label{lem:conditioning}
Suppose \(0<x_i<1\) and
\(\Pr(E_i)\le x_i\prod_{j\in N_i}(1-x_j)\).
Then \(D_J\) has positive probability for every \(J\), and every
prescription \(A\) satisfies
\begin{equation}
\label{eq:inflation}
 \Pr(A\mid D_J)
 \le \Pr(A)\prod_{j\in J\cap N(A)}(1-x_j)^{-1}.
\end{equation}
\end{lem}

\begin{proof}
First let \(J\cap N(A)=\varnothing\). Starting from the original
permutations, force the arrows of \(A\) successively. To force
\(\pi_i(x)=y\), interchange the images of \(x\) and
\(\pi_i^{-1}(y)\). This preserves the previously forced arrows.
If \(r\) arrows of color \(i\) were already fixed, each permutation
satisfying the additional arrow has exactly \(n-r\) preimages:
one can interchange its value at \(x\) with the value at any
as yet unfixed source, including \(x\) itself. The output law is
therefore the uniform conditional law given \(A\).

Moreover, forcing \(A\) preserves every event \(E_j\), \(j\in J\),
that was true before the operation. The source \(x\) of the
exchange is disjoint from that prescription. If the other exchanged
source belonged to it in color \(i\), then its target \(y\) would
belong to it as well. Thus the occurrence of any of these events
persists. In particular,
\begin{equation}
\label{eq:disjoint-test}
 \Pr(D_J\mid A)\le\Pr(D_J),\qquad
 \Pr(A\mid D_J)\le\Pr(A)
\end{equation}
whenever the second conditional probability is defined.

We prove by induction on \(\abs J\) both positivity of
\(\Pr(D_J)\) and \(\Pr(E_i\mid D_J)\le x_i\) for \(i\notin J\).
The latter bound for smaller sets gives positivity by removing
one index. Split \(J=U\sqcup W\) with \(W=J\cap N_i\).
By \eqref{eq:disjoint-test} and the chain rule,
\[
 \Pr(E_i\mid D_J)
 \le \frac{\Pr(E_i\mid D_U)}{\Pr(D_W\mid D_U)}
 \le \Pr(E_i)\prod_{j\in W}(1-x_j)^{-1}\le x_i.
\]
Each factor in the lower bound on the denominator conditions on
strictly fewer than \(\abs J\) avoidances, unless \(W\) is empty,
when the denominator is one. The empty initial set gives the
induction base. The same calculation with \(A\) in place of
\(E_i\), now using all the conditional bounds just proved, gives
\eqref{eq:inflation}.
\end{proof}

\subsection{Girth and expansion on the same graph}

\begin{proof}[Proof of Proposition~\ref{prop:finite-graphs}]
Each pair \((j,x)\) supplies one undirected edge occurrence
between \(x\) and \(\pi_j(x)\). A loop counts twice in the degree,
so this multigraph is \(6\)-regular. Set
\(g=\lceil\frac12\log_6 n\rceil\), and take \(n\) large enough
that \(3\le g<n/2\).

\emph{Short cycles.}
For each \(1\le\ell<g\), list \(\ell\) distinct vertices in
cyclic order and choose a signed color for each step. A positive
step \(x\to y\) of color \(j\) prescribes \(\pi_j(x)=y\);
a negative step prescribes \(\pi_j(y)=x\). Keep just the consistent
prescriptions with \(\ell\) distinct edge occurrences. This includes
loops and all parallel pairs, including a transposition of a single
color, but excludes using the same occurrence twice. Every short
cycle thus gives an event to exclude. Repeated descriptions are
harmless.

The probability of such a prescription is
\(\prod_{j=1}^3(n)_{\ell_j}^{-1}\le(n-g)^{-\ell}\), where
\((n)_s=n(n-1)\cdots(n-s+1)\) and \(\ell_j\) counts its arrows
of color \(j\). Give it weight \(2(n-g)^{-\ell}\).
At most \(\ell6^\ell n^{\ell-1}\) descriptions of length \(\ell\)
use any given vertex. Hence the sum of the weights incident to a
vertex is bounded by
\[
 \delta_n=\frac2n\sum_{\ell<g,\ \ell\ge1}
     \ell6^\ell\left(\frac{n}{n-g}\right)^\ell
 \le\frac{4g6^g}{5n}\le\frac{24g}{5\sqrt n}
\]
for large \(n\), since \(\exp(2g^2/n)\le2\) eventually.
All weights are then at most \(1/2\). As \(g\delta_n\to0\), the
product of one minus the neighboring weights is at least
\(\exp(-2g\delta_n)\ge1/2\). Lemma~\ref{lem:conditioning}
shows that the event \(D\) excluding all these cycles has positive
probability. On \(D\) the graph is simple and has girth at least
\(g\). In addition, for every test prescription \(A\),
\begin{equation}
\label{eq:vertex-charge}
 \Pr(A\mid D)\le e^{2\abs{V(A)}\delta_n}\Pr(A).
\end{equation}

\emph{Cuts.}
Let \(\abs B=k\le n/2\), \(k\ge1\). Each permutation has just as
many arrows leaving \(B\) as entering \(B\). If
\(\abs{\partial B}\le k/100\), at most \(r=\lfloor k/200\rfloor\)
of the \(3k\) arrows based in \(B\) leave it. Fix \(3k-r\) slots
which must have target in \(B\), say \(s_j\) slots in color \(j\).
Their internal-image event is a disjoint union over injections
into \(B\) in each color. All these prescriptions have vertex
set contained in \(B\). Summing \eqref{eq:vertex-charge} over
them costs a factor of at most \(e^{2k\delta_n}\), whereas their
total probability before conditioning is
\[
 \prod_{j=1}^3\frac{(k)_{s_j}}{(n)_{s_j}}\le(k/n)^{3k-r}.
\]
Taking a union over the sets and the omitted slots, the probability
conditional on \(D\) of any such cut at size \(k\) is bounded by
\begin{align}
\label{eq:smallcut}
 \binom nk\binom{3k}{r}e^{2k\delta_n}(k/n)^{3k-r}
 &\le \left[e^{53/50}(k/n)^{399/200}\right]^k .
\end{align}
Indeed, \(\binom nk\le(en/k)^k\) and
\(\binom{3k}{r}\le(600e)^{k/200}\le e^{k/25}\) by monotonicity
of \(x\log(3ke/x)\) for \(0<x\le3k\), with the case \(r=0\)
immediate. We took \(\delta_n\le1/100\).

For \(k\le\sqrt n\) the bracket in \eqref{eq:smallcut} is at
most \(e^{53/50}n^{-399/400}\). For \(k>\sqrt n\) it is at most
\(e^{53/50}2^{-399/200}<1\). The two geometric sums tend to
zero. Hence for every sufficiently large \(n\) there is a graph
satisfying both the girth and the cut requirements. The cut bound
implies connectedness.

\emph{The off-constants estimate.}
For \(z\ge0\) supported on at most \(n/2\) vertices, integrate the
cut estimate on the sets \(\{z^2>t\}\) over \(t\ge0\).
Cauchy--Schwarz gives, with each edge counted once,
\[
 \frac1{100}\norm z_2^2
 \le\sum_{xy}\abs{z(x)^2-z(y)^2}
 \le\left(\sum_{xy}\abs{z(x)-z(y)}^2\right)^{1/2}\sqrt{12}\,\norm z_2.
\]
For real mean-zero \(f\), subtract a median \(a\) and apply this
bound to the positive and negative parts separately. Their edge
differences have opposite signs or vanish, so the energy of \(f\)
dominates the sum of their energies. Their squared norms sum to
\(\norm{f-a}_2^2=\norm f_2^2+na^2\). Squaring the displayed
inequality after division for nonzero \(z\) proves the claimed
gap. Apply the real estimate to the real and imaginary parts for
complex functions.
\end{proof}

\section{A sparse family of labelled expanders}
\label{sec:labelling}

\subsection{Constants and graphs}

All graph metrics give unit length to each edge. Denote the order and
girth of \(\Theta_i\) by \(n_i\) and \(\sigma_i\), respectively, and set
\begin{equation}
\label{eq:constants}
 \begin{split}
 d&=6,\quad \rho=1/120{,}000,\quad \kappa=1/100,\quad \eta=1/100,\\
 c&=\tfrac{\eta}{2}\min(\kappa,1)=1/20{,}000.
 \end{split}
\end{equation}
Here \(\rho\) is a lower bound for the unnormalized Laplacian off
constants. The geometric constants are
\begin{equation}
\label{eq:geometric-constants}
 D_0=10^7,\qquad t=D_0+3,\qquad L_0=2+2t+2D_0,\qquad
 M=10^{12},\qquad \lambda=M^{-1}.
\end{equation}
In particular
\[
 0<\lambda<1/24,\qquad 12(L_0+1)\lambda<1/16 .
\]
The order of choices is important. The uniform bound \(D_0\) in
Lemma~\ref{lem:thin} will follow from a filling estimate valid for every
labelling satisfying Definition~\ref{def:long-paths}, independently of
the size of its alphabet.

\begin{lem}
\label{lem:graphs}
One can choose a sequence
\((\Theta_i)_{i\ge1}\) satisfying \eqref{eq:expander-input} such that
\begin{enumerate}
\item \(n_i>100\), \(\sigma_i>\max(3M,20/c,16)\), and the integers
\(h_i=\lfloor\lambda\sigma_i\rfloor\) are strictly increasing;
\item \(k_i=\lfloor n_i/2\rfloor\) satisfy \(k_{i+1}>(i+1)k_i\);
\item every intrinsic ball of radius at most \(\sigma_i/16\) induces
a tree on fewer than \(\eta n_i\) vertices;
\item for each subset \(B\) of the vertices of \(\Theta_i\),
\begin{equation}
\label{eq:expansion}
 \abs{\partial B}\ge \kappa\min(\abs B,n_i-\abs B),
\end{equation}
where each unoriented boundary edge is counted once.
\end{enumerate}
\end{lem}

\begin{proof}
Take the graphs of Proposition~\ref{prop:finite-graphs}. In
particular \eqref{eq:expansion} is the cut estimate of that
proposition, also for the empty and full sets.

A ball of integer radius \(r\) in a graph of girth \(\sigma\)
induces a tree if \(2r+1<\sigma\): an edge outside a breadth-first
tree gives a cycle of length at most \(2r+1\). In a \(d\)-regular
graph this tree has
\[
 N_d(r)=1+d\sum_{j=0}^{r-1}(d-1)^j
\]
vertices, since every vertex strictly inside the ball has all its
neighbors in the ball. Now
\[
 \frac{N_d(\lfloor\sigma/16\rfloor)}
      {N_d(\lfloor(\sigma-2)/2\rfloor)}
 \longrightarrow0\qquad(\sigma\longrightarrow\infty)
\]
and the denominator is at most the order of the graph.
The girths tend to infinity with the orders by
\eqref{eq:expander-input}. Thus we can meet all the conditions
inductively. To fix the sequence, at each step take the least
admissible order and then the first adjacency matrix in lexicographic
order on that vertex set, numbered from \(1\).
\end{proof}

\subsection{Words across the family}

An oriented path is simple if its vertices are distinct and immersed
if it has no immediate retracing. Write \(S^{\pm1}\) for a finite
alphabet \(S\) together with its formal inverses. Reversal of an edge
inverts its label. A labelling is reduced if the outgoing edges at any
vertex have distinct labels.

\begin{defn}
\label{def:long-paths}
A reduced labelling of the disjoint union of the graphs has the
\emph{long path property} at scale \(\lambda\) if the word on a simple
path of length at least \(\lambda\sigma_i\) in \(\Theta_i\) labels no
other oriented simple path in the union.
\end{defn}

The following argument for sparse families follows \cite[\S3]{Yu26}.
The two issues are coincidences in different graphs and coincidences
between intersecting paths in the same graph. We separate them by using
different coordinates of the alphabet. For background on small
cancellation labellings see \cite{Osa20}.

\begin{lem}[Finite local lemma]
\label{lem:local}
Let each event \(E\) in a finite family be independent of the
collection of events outside \(\{E\}\cup N_E\), where \(N_E\)
is a set of other events. If \(0<x_E<1\) and
\[
 \Pr(E)\le x_E\prod_{J\in N_E}(1-x_J)
\]
for every \(E\), then the probability of avoiding all events is positive.
\end{lem}

\begin{proof}
Induct on the size of a set \(U\) of other events to bound
\(\Pr(E\mid\bigcap_{J\in U}J^c)\) by \(x_E\). The induction
hypothesis and the chain rule first give positivity of the
conditioning event. Condition on the complements of the
non-neighbors in \(U\). Independence gives \(\Pr(E)\) before
the remaining conditioning. If \(U\cap N_E\ne\varnothing\), the
numerator in that further conditional probability is bounded by
\(\Pr(E)\), and the denominator is at least
\(\prod_{J\in U\cap N_E}(1-x_J)\) by the chain rule and induction.
This gives the required bound, including the case of no neighbors.
A final use of the chain rule gives the lower bound
\(\prod_E(1-x_E)>0\).
\end{proof}

\begin{prop}
\label{prop:labelling}
The family of Lemma~\ref{lem:graphs} admits a reduced labelling
with the long path property. One may take
\begin{equation}
\label{eq:alphabet}
 \begin{split}
 C&=6^{4M+1},\qquad L=256C,\qquad J=C^6,\\
 S&=\{1,\ldots,L\}\times\{1,\ldots,11\}\times\{1,\ldots,J\}.
 \end{split}
\end{equation}
\end{prop}

\begin{proof}
Orient each edge from the smaller to the larger numbered vertex.
Use a positive letter in that orientation. For \(h=h_i\), the
number of oriented simple paths of length \(h\) in \(\Theta_i\)
is at most
\[
 n_i6^h\le C^h,
 \qquad \sigma_i<M(h+1)\le 2Mh.
\]

\emph{Different graphs.}
Having chosen the first coordinates on the earlier graphs, choose
independent uniform first coordinates on the unoriented edges of the
next graph. For each earlier \(j\) and each simple path of length
\(h_j\) in the new graph, forbid its unsigned first-coordinate word
from matching any such word in \(\Theta_j\). Its edges are distinct,
so the probability of this event is at most
\((C/L)^{h_j}=256^{-h_j}\).

A path of length \(h\) shares an edge with at most
\(2h h_j6^{h_j-1}\le h h_j12^{h_j}\) oriented paths of length
\(h_j\), by specifying a common edge, its position and direction and
then extending both ways. Events on edge-disjoint paths use disjoint
variables. Give an event of length \(h\) weight \(48^{-h}\). Since
the earlier lengths are distinct, the sum of the neighboring weights
is at most
\[
 h\sum_{j}h_j(12/48)^{h_j}
 \le h\sum_{\ell\ge1}\ell\,4^{-\ell}=4h/9.
\]
The inequality \(\log(1-x)\ge-2x\) for \(0\le x\le1/2\)
bounds the product in Lemma~\ref{lem:local}, including the factor
\(48^{-h}\), from below by \(48^{-h}e^{-8h/9}>256^{-h}\).
Thus a first-coordinate coloring exists at each stage.

\emph{One graph.}
The second coordinate is a proper edge coloring, obtained greedily
since an edge meets at most ten others. Give the edges independent
uniform third coordinates. Suppose two different simple paths of
length \(h_i\) have the same signed second-coordinate word. They
cannot use the same edge at the same position. Opposite traversals
would give opposite signs, while a common directed edge at that
position determines the two paths forwards and backwards by
reducedness.

The equalities required of the third coordinates form a loopless
multigraph on the unoriented edges used, with \(h_i\) requirements
and degree at most two. Indeed, each edge occurs at most once on
each path. A component on \(v\ge2\) vertices with \(e\) requirements
contributes probability \(J^{-(v-1)}\), and \(e\le v\le2(v-1)\),
including a double edge. Distinct components use disjoint variables.
The union bound over the ordered pairs of paths is at most
\[
 C^{2h_i}J^{-h_i/2}=C^{-h_i}<1.
\]
Choose the first successful coloring in lexicographic order at each
step, ordering the edges by their endpoints. Equal words in two
graphs would agree in the unsigned first coordinate on the prefix
of the earlier length. In a single graph the length-\(h_i\) prefix
identifies the path, and the continuation is forced by reducedness.
This proves the assertion.
\end{proof}

\section{Lifted paths and plane diagrams}
\label{sec:diagrams}

Throughout these two sections let \((\Theta_i)\) be finite,
connected, simple \(6\)-regular graphs with a reduced labelling
satisfying Definition~\ref{def:long-paths}. Suppose that
\(0<\lambda<1/24\) and \(\lambda\sigma_i>3\) for all \(i\).
These conditions suffice through Lemma~\ref{lem:thin}.
For the simultaneous overlap and cycle decomposition we require
in addition \(12(L_0+1)\lambda\le1/16\), with \(L_0\) as in
\eqref{eq:geometric-constants}. Both families in the paper
use \(\lambda=10^{-12}\), which satisfies this inequality.
The multiplicity of a given girth plays no role here.

\subsection{The exterior lift}

Let
\begin{equation}
\label{eq:presentation}
 \Gamma=\langle S\mid \text{labels of closed walks in the }\Theta_i\rangle,
 \qquad X=\Cay(\Gamma,S).
\end{equation}
Initially \(X\) is the formal labelled Cayley graph: from each \(g\)
there is a directed edge to \(gs\) for each positive generator \(s\)
and the reverse traversal has label \(s^{-1}\). We have not yet
excluded loops or parallel edges. Fix the vertex numbered \(1\) in
each \(\Theta_i\). Reading a path from this vertex defines
\(\phi_i:\Theta_i\to X\), since the concatenation of one choice
with the reverse of another gives a relator.

A plane diagram is a finite connected plane graph. We read the
contour of each face with its incidences; a contour may repeat
vertices and edges. We use the edge-path form of van Kampen's lemma.
The exterior word is freely equal to a product of conjugates of the
oriented bounded-face words, one per face. Conversely such a product
gives a diagram with at most that many faces, with the prescribed
based exterior word. One may fold inverse edges and insert boundary
spurs. There is also a version for walks with specified target
vertices, using actual directed edges and their reverses as letters.
Throughout we distinguish a position on a contour from the vertex
visited at that position.

\begin{prop}[Vertex separation]
\label{prop:injection}
Each \(\phi_i\) is injective on vertices.
\end{prop}

\begin{proof}
Suppose \(u\ne v\) have the same image. A path from \(u\) to \(v\)
has null word in \(\Gamma\). Choose a plane diagram for that
word and mark the position where the exterior reading starts and
ends. Record the actual lift of the exterior as a linear walk from
\(u\) to \(v\), and separately a closed source lift of each bounded
contour. The face relations give a consistent group evaluation
of diagram vertices. Two visits to the same group vertex need not
yet give the same source vertex.

Among all such diagrams, varying the pair, path and source graph,
minimize first the number \(F\) of bounded faces and then the
number \(E\) of edges. We describe the reductions in some detail,
since one of them uses the minimum over \emph{all} the source graphs.

\medskip
\emph{Short contours and mergers.}
No bounded face has freely trivial word. Otherwise we could omit
its conjugate in the contour identity and rebuild a diagram with
fewer faces and the same based exterior word and exterior lift.
A closed source walk shorter than its girth reduces to the empty
walk by retracings: a nonempty reduced closed walk contains a simple
cycle. Hence each face has perimeter at least its source girth.

Compare the two occurrences of a shared edge in the same physical
direction in the diagram. We say that their lifts agree when they
give the same directed edge in the disjoint union of the sources.
If distinct bounded faces agree there, delete the edge. It is a
nonbridge, so the graph stays connected, even for a loop edge.
The two faces merge, and splicing the remainders of their contours
gives a closed source lift. Repeated vertices or other shared edges
are allowed on the new contour. This decreases \(F\). If one
occurrence is exterior, replace just that occurrence by the
complementary face walk. Agreement preserves the endpoints of the
linear exterior lift, also when the occurrence is first or last.
Again \(F\) decreases.

\medskip
\emph{Leaves and bridges.}
At an unmarked leaf the unique contour entering the leaf retraces
the incident edge. Reducedness forces the same retracing on its
lift. Removing the leaf preserves the lifts and decreases \(E\).

Suppose a bridge \(e\) occurs twice on a bounded face \(D\).
Deleting its open edge gives an exterior component \(K\) and a
component \(J\) reached by the excursion \(e\gamma\bar e\) on
\(D\). Here \(\gamma\) is the exterior contour of \(J\), possibly
empty if \(J\) is a point. Indeed, following the contour from the
first crossing into \(J\) to the crossing back traces exactly this
walk. Deleting the bridge closes the two portions of the contour
separately and leaves the other contour cycles unchanged. In
particular the original exterior contour in \(K\) persists. The
corner at which the bridge was attached belongs to a different,
bounded region of \(K\). Thus \(F(K)\ge1\), and Euler's formula
gives \(F(K)+F(J)=F\).

The endpoints of the \emph{lift} of \(\gamma\) in the source of
\(D\) have equal group image by the diagram \(J\). If the lifted
endpoints were distinct, \(J\) would exhibit a collision with
\(F(J)<F\), contrary to the global minimum. With the endpoints
equal, reducedness identifies the lifted bridge traversals as
inverses. We may therefore omit \(e\gamma\bar e\) from \(D\),
retaining a closed lift on the shortened face of \(K\). This
preserves the exterior and decreases \((F,E)\) lexicographically.

\medskip
\emph{Arcs.}
Suppress the unmarked bivalent vertices, calling the resulting
chains arcs. A loop arc is allowed. Connectedness and the mark
exclude a wholly suppressed circle. On either side of an arc the
contour lift is continuous through its interior vertices. An arc
incident to a bounded face has a different contour on the opposite
side, since a single face on both sides of an edge would make that
edge a bridge. The two lifts disagree on every edge by the merger
argument.

An arc of length greater than two has freely reduced linear word.
Otherwise, a cancelling pair has an unmarked bivalent middle and
three distinct vertices, even on a loop arc, where only the two
ends of the full chain can coincide. Contract the two-edge tree
in the plane. The outer vertices have the same group value, which
we give to the contracted vertex; no other edge met the middle.
Every lifted occurrence of the pair retraces by reducedness.
Thus the contraction preserves all lifts, keeps \(F\) fixed and
lowers \(E\) by two.

Let the source girths on the two sides of a bounded-face arc be
\(\sigma,\sigma'\). If its length were at least
\(\lambda\min(\sigma,\sigma')\), take a prefix of length
\(\lceil\lambda\min(\sigma,\sigma')\rceil\). The arc has length
greater than two, so both lifted prefixes are immersed. The prefix
length is strictly less than either girth, and consequently both
prefixes are simple. In the smaller-girth graph the prefix reaches
the uniqueness threshold. Definition~\ref{def:long-paths} then
identifies the lifted edges already at the first position, a
contradiction. Shortness relative to both girths has thus been
established without using injectivity.

\medskip
\emph{Counting.}
Write \(b\) and \(v_D\) for the numbers of arcs and vertices after
suppression. With at most \(m\) marked vertices, Euler's identity
and the sum of valences give
\[
 v_D-b+F=1,\qquad 2b\ge3(v_D-m),\qquad b\le3F+3m-3.
\]
These inequalities include the isolated marked vertex. A face of
source girth \(\sigma\) has perimeter at least \(\sigma\) and all
its incident arcs have length less than \(\lambda\sigma\).
Counting incidences with multiplicity gives \(F/\lambda\le2b\), so
\begin{equation}
\label{eq:diagram}
 (1/\lambda-6)F\le 6m-6.
\end{equation}
There is just one mark here. Thus \(F=0\), and the exterior word
of the resulting tree freely cancels. Each free cancellation lifts
to a retracing by reducedness. The lifted path closes, contradicting
\(u\ne v\).
\end{proof}

\subsection{Adjustable sides}

Write \(P_{g,i}=g\phi_i(\Theta_i)\) and call this labelled subgraph
a copy. We retain its index and source coordinates. A simple path
shared by two copies is simple on both lifts. If its length reaches
the uniqueness threshold for either of them, the two source paths
agree. Equality \(g\phi_i(v)=g'\phi_i(v)\) at the first vertex then
forces \(g=g'\). Each source contains such a path on a shortest
cycle. In particular distinct indices give distinct labelled
subgraphs.

Adjoin a separate vertex \(c_P\) to each copy \(P\), joined by a
unit edge to every vertex of \(P\). Denote the resulting graph by
\(\TildeX\) and write \(\sigma(P)=\sigma_i\) for a copy of type
\(i\). We adapt the adjustable sides of \cite[\S2]{OpenAI26},
using Proposition~\ref{prop:injection} in place of an isometry
assertion.

\begin{lem}
\label{lem:adjustable}
Split a nonempty closed walk in \(\TildeX\), based at a group
vertex, into \(m\) sides, each a generator edge or a two-edge
passage through a center. Inflate every center passage to an
adjustable walk in its assigned copy between the prescribed endpoints.
Among all inflated walks and their diagrams minimize \((F,E)\).
Mark the side breaks and suppress the unmarked bivalent vertices.
Then \eqref{eq:diagram} holds and
\begin{equation}
\label{eq:arcs}
 F\le m-1,\qquad b\le6m.
\end{equation}
An arc incident to a generator side has length one. An arc with
two different copy assignments has length less than
\(\lambda\sigma(P)\) for either assignment \(P\).
\end{lem}

\begin{proof}
Every bounded face is assigned a copy by translating its closed
source lift to the initial group vertex. Mark the side-ending
positions and their vertices. An adjustable side may be empty;
it still has its assigned copy and its marked position. There are
at most \(m\) marked vertices and at least one.

We spell out the differences from Proposition~\ref{prop:injection}.
A short face can still be omitted from the contour identity.
Incidences with the same assigned copy have equal lifts by
injectivity. We can therefore merge two such bounded faces, or
one such face and an adjustable side, at their shared edge.
Endpoints and order of the sides are preserved, even if a side
becomes empty. At a bounded-face bridge the two ends of the inner
excursion now have equal lifts directly by injectivity. Its removal
does not affect the exterior. A retracing at an unmarked exterior
leaf belongs to one adjustable side, since generator endpoints and
side breaks are marked.

After suppression, an arc has constant incidence types on both
sides: a change of side requires a mark. An incidence with a
generator side forces length one. Each bounded-face arc otherwise
has different copy assignments. The same two-edge contraction
excludes cancellations on arcs of length greater than two, including
an exterior bridge between different adjustable sides. The prefix
test with the smaller girth identifies coinciding source paths and
then the indexed translates. Thus an arc with different assignments
is short relative to both girths. The face count now gives
\eqref{eq:diagram} as before, and \(\lambda<1/24\) implies
\eqref{eq:arcs}. The argument includes trees and an empty inflation.
A marked vertex visited repeatedly may split further arcs, but
only its prescribed positions change the exterior side.
\end{proof}

\begin{cor}
\label{cor:simple}
The Cayley graph \(X\) is simple.
\end{cor}

\begin{proof}
For a closed word of one or two fixed generator sides,
\eqref{eq:diagram} forces \(F=0\) since \(1/\lambda-6>6\).
Such a word freely cancels. This excludes generator loops,
coincident terminal vertices of distinct outgoing letters and
positive generators representing involutions.
\end{proof}

\section{Uniform fillings and simultaneous overlaps}
\label{sec:overlap}

Write \(d_P\) for intrinsic distance in a copy \(P\) and
\(\widehat d\) for vertex distance in \(\TildeX\). The first
estimate compares these metrics along walks avoiding one center.

\begin{lem}[Avoidance and filling]
\label{lem:filling}
If a walk of length \(L\) from \(x\) to \(a\) in \(\TildeX\)
avoids \(c_P\), with \(x,a\in P\), then
\begin{equation}
\label{eq:avoidance}
 d_P(x,a)\le 12(L+1)\lambda\sigma(P).
\end{equation}
Every closed walk of length \(n\) in \(\TildeX\) is freely equal
to a product of conjugates of at most \(12n\) closed walks of
length at most four.
\end{lem}

\begin{proof}
The first inequality is immediate if \(x=a\). Otherwise close the
walk by a designated passage through \(c_P\). There are at most
\(L+1\) sides, only one assigned to \(P\). In a minimizing diagram
of Lemma~\ref{lem:adjustable}, a face opposite the designated side
must have a different assignment. An opposed exterior incidence
occurs across a bridge. Both traversals of this bridge cannot
belong to the same designated side. Indeed, between the earlier
traversal and its retracing in the linear side walk the contour
visits a whole component, with no prescribed break. An empty side
would also give a break. Other visits to a marked vertex do not
add marked positions. Remove the intervening component and the
bridge. The retained endpoint is the same on both visits and
therefore has the same source coordinate. This shortens just the
designated side; the face count cannot increase, and the edge
count drops. This contradicts minimality. All opposite exterior
incidences thus belong to a generator edge or another assignment.
The adjusted path in \(P\) consists of at most \(2b\le12(L+1)\)
arc occurrences, each shorter than \(\lambda\sigma(P)\).

For the second assertion base a nonconstant loop cyclically at a
group vertex and apply Lemma~\ref{lem:adjustable} with \(m\le n\).
Represent each oriented arc by a path between its target endpoints,
using the reverse path on the opposite traversal. Keep the generator
edge whenever the arc has a generator-side incidence. Otherwise
use a two-edge passage through the center of either incident copy.

Around a bounded face assigned to \(P\), replace each such path by
the two edges through \(c_P\). The cost per occurrence is a closed
walk of length at most four. The resulting face walk freely cancels
through \(c_P\). The plane contour identity, with these representatives
substituted for the arcs, now fills the substituted exterior for a cost
at most the number of bounded-face incidences. On each adjustable
exterior side make the same replacements through its own center.
The consecutive passages reduce to the original one. An empty
inflation requires only the insertion of a backtrack, and a generator
side needs no change. The total cost is at most \(2b\le12n\).
This argument counts incidences also on self-intersecting contours
and bridges. A constant loop needs no relations.
\end{proof}

\subsection{A perimeter bound for thick triangles}

Only vertex thinness is needed. We give the estimate with a constant
independent of the alphabet and of \(\lambda\).

\begin{lem}
\label{lem:thin}
Let \(Y\) be a connected unit-edge graph satisfying the filling
conclusion of Lemma~\ref{lem:filling}. In every triangle with three
vertex-geodesic sides, each vertex on a side is within \(D_0=10^7\)
of a vertex on one of the other sides.
\end{lem}

\begin{proof}
Write \(d_Y\) for vertex distance. First suppose a loop of length \(n\)
has four successive intervals \(A,B,C,D\), with adjacent intervals
sharing their common corner, and
\[
 d_Y(A,C)\ge r,\qquad d_Y(B,D)\ge r
\]
for an integer \(r>0\). Map each vertex \(v\) to
\[
 \big(\min(r,d_Y(v,A)),\,\min(r,d_Y(v,B))\big)\in[0,r]^2.
\]
The four intervals map into the left, bottom, right and top sides
of the square. Each corner maps to the corresponding corner of the
square. The polygonal image therefore has signed area of absolute
value \(r^2\). Indeed, the sum of half the determinants of successive
points on a line segment depends only on the endpoints. Backtracking
along the segment does not change it.

The signed area is additive on concatenated loops. Opposite traversals
cancel, including those in conjugating paths. On a loop of length
at most four translate the first image point to the origin. Each
coordinate changes by at most one per edge and hence has magnitude
at most four after translation. Each determinant has magnitude at
most \(32\), so the absolute area is at most \(64\). The filling
estimate gives
\begin{equation}
\label{eq:area}
 r^2\le64\cdot12n.
\end{equation}

Fix \(N\ge1\) and take the maximum \(u\), over all triangles of
perimeter at most \(N\) and all vertices on a chosen side, of the
distance to the union of the other sides. Degenerate triangles
are included. These distances are integers between zero and \(N\),
so the maximum is attained without a local finiteness assumption.
We may assume \(u\ge8\). Choose an attaining triangle and vertex
\(x\), and call the side containing \(x\) the base. Its endpoints
are at distance at least \(u\) from \(x\), as is every vertex
on the two other sides.

On each side retain the interval between the first and last vertices
at distance at most \(10u\) from \(x\), if there are any. An interval
may consist of a single vertex. Its length is at most \(20u\) by
geodesicity. At most six geodesic segments are omitted. Each omitted
segment has all its vertices at distance at least \(10u\) from \(x\):
a transition from distance greater than \(10u\) to distance at most
\(10u\) has nearer endpoint at exactly \(10u\). An entire omitted
side counts as one segment.

For every endpoint \(y\) of an omitted segment choose one geodesic
from \(x\) to \(y\), consistently at shared endpoints, and let \(p_y\)
be its vertex at radius \(4u\). For an omitted segment \([y,z]\)
the triangle with this side and the two chosen radial geodesics
has perimeter at most \(N\). Indeed the complementary boundary
arc in the original triangle contains the chosen occurrence of \(x\)
and has length at least \(d_Y(x,y)+d_Y(x,z)\). Every vertex of
\([y,z]\) is at least \(6u\) from \(p_y\). By the definition of
\(u\) there is a vertex on the other radial geodesic within \(u\)
of \(p_y\). Its radius differs from \(4u\) by at most \(u\).
Consequently \(d_Y(p_y,p_z)\le2u\), and a shortest joining path
stays at radius at least \(2u\).

Replace each omitted segment by this short path. Two consecutive
omitted segments share their projected endpoint. At a junction with
a retained interval insert the radial path from radius \(4u\) to
the endpoint at radius \(10u\). This costs at most \(6u\) and
stays at radius at least \(4u\). Two retained intervals need no
connector. These prescriptions also include a single retained
vertex, repeated endpoints, and a far side of length zero, which
becomes a single projected vertex. The new walk is closed and
its length \(n\) satisfies
\begin{equation}
\label{eq:perimeter}
 n\le 3(20u)+6(2u)+12(6u)=144u.
\end{equation}

Set \(r=\lfloor u/4\rfloor\). The retained base contains the offsets
\(-2r,-r,r,2r\) measured from \(x\). Take \(A=[-r,r]\),
\(B=[r,2r]\), \(D=[-2r,-r]\) on that base and \(C\) the remaining
interval from \(2r\) to \(-2r\). All vertices of \(C\) have radius
at least \(2r\), by geodesicity on the base, the choice of \(x\)
on the original triangle, and the bounds on the replacement paths.
Hence \(d_Y(A,C)\ge r\), while \(d_Y(B,D)\ge2r\) along the base
geodesic. By \eqref{eq:area} and \eqref{eq:perimeter},
\[
 u^2/64\le r^2\le 64\cdot12\cdot144u.
\]
We used \(r\ge u/8\) for \(u\ge8\). Thus
\(u\le7{,}077{,}888<10^7\), independently of \(N\), as required.
\end{proof}

\subsection{A single ball for all intersections}

\begin{prop}[Simultaneous overlap]
\label{prop:overlap}
Assume \(12(L_0+1)\lambda\le1/16\) in addition to the hypotheses
at the beginning of Section~\ref{sec:diagrams}.
Root \(\TildeX\) at a group vertex or a center \(R\).
For each copy \(P\) with \(c_P\ne R\) there is an induced
intrinsic ball \(B_P\) in \(P\) of radius at most \(\sigma(P)/16\)
such that
\begin{equation}
\label{eq:overlap}
 P\cap Q\subseteq B_P
 \quad\text{if}\quad
 Q\ne P,\quad \widehat d(c_Q,R)\le \widehat d(c_P,R).
\end{equation}
For the graphs of Lemma~\ref{lem:graphs}, \(B_P\) is a tree with
fewer than \(\eta\abs P\) vertices.
\end{prop}

\begin{proof}
Put \(A=c_P\), and fix one geodesic from \(A\) to \(R\).
Let \(a\) be its first group vertex. Given \(Q\) as in
\eqref{eq:overlap} and \(x\in P\cap Q\), put \(B=c_Q\).
The path \(A,x,B\) is geodesic since distinct centers are not
adjacent. A geodesic from \(B\) to \(R\) avoids \(A\), since a
path via \(A\) has length at least \(2+\widehat d(A,R)\).

If \(\widehat d(A,R)\ge t\), take \(z\) on the fixed geodesic
at distance \(t\) from \(A\). Every vertex of \(A,x,B\) is at
least \(t-2>D_0\) from \(z\). Lemmas~\ref{lem:filling}
and~\ref{lem:thin} give \(y\in[B,R]\) within \(D_0\) of \(z\).
A shortest path from \(y\) to \(z\) avoids \(A\). The walk from
\(x\) through \(B,y,z\) to \(a\) thus avoids \(A\) and has length
at most
\[
 1+(2+t+D_0)+D_0+(t-1)=L_0,
\]
since \(\widehat d(B,y)\le\widehat d(B,A)+t+\widehat d(z,y)\).
If \(\widehat d(A,R)<t\), the walk from \(x\) via \(B,R\) to \(a\)
has length at most \(2\widehat d(A,R)\le L_0\). This also covers
\(B=R\) and equally distant centers.

By \eqref{eq:avoidance}, \emph{all} the vertices \(x\) so obtained
lie in the intrinsic ball about \(a\) of radius
\[
 r_P=\lfloor12(L_0+1)\lambda\sigma(P)\rfloor
 \le \sigma(P)/16.
\]
Its center was fixed before the choice of \(Q\). The last assertion
follows from Lemma~\ref{lem:graphs}.
\end{proof}

\begin{cor}
\label{cor:cycles}
Under the hypotheses of Proposition~\ref{prop:overlap},
different indexed copies have different vertex sets. Moreover,
for finite-support cycles over \(\F_2\) the inclusions of the copies
give an internal algebraic direct sum
\begin{equation}
\label{eq:cycles}
 Z_1(X;\F_2)=\bigoplus_P Z_1(P;\F_2).
\end{equation}
\end{cor}

\begin{proof}
The induced ball of radius at most \(\sigma(P)/16\) is
a tree by the girth bound. In particular it cannot contain an
entire finite \(6\)-regular copy. If two indexed copies have the
same vertex set, root at a common vertex. Both centers are at
distance one; \eqref{eq:overlap} gives just that contradiction.

A finite even edge set splits into closed trails. The word of each
trail is trivial in \(\Gamma\). Summing the bounded-face contours
of a finite filling modulo two gives the exterior chain, since the
two interior incidences of every edge cancel, including bridges.
Each bounded contour is carried by a copy, which proves spanning.

In a relation among finitely many distinct copies with all cycle
terms nonzero, choose a farthest center from a group vertex. Each
support edge of its cycle cancels against another participating
copy. Both endpoints therefore belong to the same ball of
Proposition~\ref{prop:overlap}. The ball is induced, so the cycle
lies in a tree, a contradiction.
\end{proof}

\part{A Liouville trace and a uniform spectral gap}
\section{Finite codes and the semidirect product}
\label{sec:codes}

The relations on all translates of the graphs are imposed at once.
To compute their restriction to a single copy we shall use
Proposition~\ref{prop:overlap} with a center, rather than a group
vertex, as root. We follow the prime-field construction of
\cite[\S4]{OpenAI26}.

\subsection{A prescribed word}

Let \(p\) be the least prime exceeding
\(\max\{2,\binom{2\abs S}{6}\}\). Order the letters of \(S\)
lexicographically, followed by their inverses in the same order.
Assign to the six-element subsets of \(S^{\pm1}\) the distinct
nonzero elements
\[
 1,\ldots,\binom{2\abs S}{6}\quad\text{of }\F_p
\]
in lexicographic order. Write \(\mathcal J(a)\) for the subset
assigned the symbol \(a\); put \(\mathcal J(a)=\varnothing\) for
unused symbols. The outgoing labels at a vertex \(x\) of \(\Theta_i\)
determine its symbol \(w_i(x)\). The resulting prescribed word
\(w_i\in\F_p^{\Theta_i}\) has no zero coordinate.

\begin{lem}
\label{lem:codes}
For each \(i\) there is a \(k_i\)-dimensional subspace
\(C_i\subseteq\F_p^{\Theta_i}\) containing \(w_i\) such that
\[
 \abs{\supp z}>\eta n_i
 \qquad(0\ne z\in C_i\cup C_i^\perp).
\]
Orthogonality is with respect to the usual bilinear dot product.
\end{lem}

\begin{proof}
Write \(n=n_i\), \(k=k_i\), \(w=w_i\).
Choose a uniform \(k\)-plane \(C\) containing the line spanned by
\(w\). For a vector off this line, counting in the quotient gives
\[
 \Pr(z\in C)=\frac{p^{k-1}-1}{p^{n-1}-1}\le p^{k-n}.
\]
The perpendicular is uniform among the \((n-k)\)-planes in
\(w^\perp\). For \(0\ne z\in w^\perp\) we have
\[
 \Pr(z\in C^\perp)=\frac{p^{n-k}-1}{p^{n-1}-1}\le p^{1-k},
\]
and the probability is zero outside \(w^\perp\). This uses
nondegeneracy of the ambient form, even if \(w\in w^\perp\).

With \(r=\lfloor\eta n\rfloor\), the number of words of weight
at most \(r\) is bounded by
\[
 \sum_{j=0}^{r}\binom nj(p-1)^j
 \le p^{\eta n}2^{nH_2(\eta)}<p^{n/4},
\]
where \(H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)\).
Indeed, setting \(u=\eta/(1-\eta)<1\) gives
\(\sum_{j\le r}\binom nj\le u^{-\eta n}(1+u)^n\), and
\(H_2(1/100)<0.09\). No nonzero word of this weight belongs to
the prescribed line. The union bound is at most
\[
 p^{n/4}(p^{k-n}+p^{1-k})
 \le p^{-n/4}+p^{3/2-n/4}<1,
\]
since \(k=\lfloor n/2\rfloor\) and \(n>100\).
\end{proof}

Choose the first admissible subspace in lexicographic order of
reduced row echelon bases. The code \(C_i\), its perpendicular
and the word \(w_i\) transport to \(C_P,C_P^\perp,w_P\) on each
indexed copy \(P\) of type \(i\).

\subsection{Relations and finite marginals}

Regard \(\F_p^P\) as a subspace of the finitely supported functions
\(\F_p^{(\Gamma)}\) by extension by zero. Left translation permutes
the relation spaces \(C_P^\perp\). Put
\begin{equation}
\label{eq:group}
 W=\sum_P C_P^\perp,\quad V=\F_p^{(\Gamma)}/W,\quad
 H=V\rtimes\Gamma,\quad v_*=[\mathbf e_1].
\end{equation}
Here the sum is algebraic and \(\mathbf e_1\) is the coordinate
vector at the identity of \(\Gamma\). The lifts of \(S\) and
\((v_*,1)\) generate \(H\). Indeed conjugation gives every translate
of \(v_*\), and scalar multiplication over the prime field is
repeated addition.

\begin{lem}
\label{lem:marginals}
For every copy \(P\) one has
\begin{equation}
\label{eq:intersection}
 W\cap\F_p^P=C_P^\perp.
\end{equation}
Identify \(\Omega=\widehat V\) with \(\Hom_{\F_p}(V,\F_p)\)
by sending \(\omega\) to the character
\(v\mapsto\exp(2\pi i\omega(v)/p)\).
For Haar probability on \(\Omega\), the restriction of the pattern
\(X_\omega(h)=\omega(hv_*)\) to a copy \(P\) of type \(i\)
is uniform on \(C_P\). In particular,
\begin{equation}
\label{eq:pattern}
 \Pr\{X_\omega|_P=w_P\}=p^{-k_i}.
\end{equation}
\end{lem}

\begin{proof}
Write an element of the left side of \eqref{eq:intersection} as
a finite sum of dual words, combining terms on each copy and
discarding zeros. Suppose a summand on another copy remains.
Root \(\TildeX\) at \(c_P\) and choose a farthest such copy \(Q\).
Its single overlap ball contains all intersections with \(P\)
and with every other participating copy, including ties.
Lemma~\ref{lem:codes} gives a nonzero coordinate of the summand
on \(Q\) outside that ball. This coordinate is outside \(P\)
and cannot cancel. The contradiction proves the inclusion in
\(C_P^\perp\); the converse follows from the definition.

The restricted quotient \(q_P:\F_p^P\to V\) thus has kernel
\(C_P^\perp\). Since
\[
 \omega(q_P z)=\langle z,X_\omega|_P\rangle,
\]
every restriction belongs to \(C_P\). Conversely for \(a\in C_P\)
the rule \(q_Pz\mapsto\langle z,a\rangle\) defines a functional
on \(\im q_P\). Extending it to \(V\) realizes \(a\) as a
restriction. The restriction map is a continuous surjective
homomorphism onto the finite group \(C_P\), hence carries Haar
probability to the uniform measure. There are \(p^{k_i}\) words
in \(C_P\).
\end{proof}

\section{The uniform spectral gap}
\label{sec:spectrum}

\subsection{The operator in the scalar group ring}

Write \(v\) for the unitary of \((v_*,1)\) and \(u_s\) for that
of \((0,s)\). For each signed generator \(s\), put
\(A_s=\{a\in\F_p:s\in\mathcal J(a)\}\).
With \(\zeta=\exp(2\pi i/p)\) define
\begin{equation}
\label{eq:operator}
 f_s=\frac1p\sum_{a\in A_s}\sum_{j=0}^{p-1}\zeta^{-ja}v^j,\qquad
 T=dI-\sum_{s\in S^{\pm1}} f_s u_s f_{s^{-1}}\in\C[H].
\end{equation}
Fourier transform on \(V\) identifies
\(C_r^*(H)=C(\Omega)\rtimes_r\Gamma\), for the action
\((g\omega)(v')=\omega(g^{-1}v')\). The unitary \(v\)
becomes the function \(\zeta^{\omega(v_*)}\); hence \(f_s\)
is precisely the characteristic function of the clopen set
\(\{\omega:\omega(v_*)\in A_s\}\). In particular \(T\) is
self-adjoint.

In the regular representation induced from evaluation at \(\omega\),
with the group index inverted, one has
\begin{equation}
\label{eq:regular}
 \begin{aligned}
 (\pi_\omega(f)\xi)(h)&=f(h^{-1}\omega)\xi(h),\\
 (\pi_\omega(u_s)\xi)(h)&=\xi(hs).
 \end{aligned}
\end{equation}
The direct sum over \(\omega\in\Omega\) is faithful for the reduced
norm since the point evaluations together are faithful on \(C(\Omega)\).

\begin{defn}
\label{def:enabled}
The graph \(G_\omega\) on \(\Gamma\) has the edge from \(h\) to \(hs\)
when
\[
 s\in\mathcal J(X_\omega(h)),\qquad
 s^{-1}\in\mathcal J(X_\omega(hs)).
\]
Call these edges enabled. A copy \(P\) is \emph{valid} if
\(X_\omega|_P=w_P\). Write \(U_\omega\) for the complement of the
union of the valid copies.
\end{defn}

Since \((h^{-1}\omega)(v_*)=X_\omega(h)\),
\eqref{eq:operator} and \eqref{eq:regular} give
\[
 \pi_\omega(T)=dI-\Adj(G_\omega),\qquad
 0\le\pi_\omega(T)\le2dI.
\]
Indeed, \(G_\omega\) is undirected and simple, of degree at most
\(d\). On a valid copy the \(d\) incident edges at each vertex
exhaust the allowed letters. Thus every valid copy is a whole
connected component. Distinct valid copies are disjoint by
Corollary~\ref{cor:cycles}. No enabled edge joins \(U_\omega\)
to its complement.

\subsection{The deficit on finite subsets}

We use the cycle argument of \cite[\S5]{OpenAI26}. For each
\(P\) and \(B\subseteq P\), let \(e_{\omega,P}(B)\) count the
enabled edges of \(P\) with both ends in \(B\).

\begin{lem}
\label{lem:local-deficit}
On an invalid copy \(P\), every \(B\subseteq P\) satisfies
\[
 d\abs B-2e_{\omega,P}(B)\ge c\abs B.
\]
\end{lem}

\begin{proof}
The restriction to \(P\) belongs to \(C_P\) by
Lemma~\ref{lem:marginals}. Its difference from the prescribed word
is nonzero, hence supported at more than \(\eta n\) vertices by
Lemma~\ref{lem:codes}, where \(n=\abs P\). At each of these vertices
at least one prescribed incidence is missing: a different symbol
permits either a different \(d\)-element set or no letters at all.

If \(n-\abs B\ge\eta n/2\), the deficit is at least the original
edge boundary of \(B\) in \(P\). By \eqref{eq:expansion} this is
at least \((\kappa\eta/2)\abs B\). Otherwise more than \(\eta n/2\)
of the discrepant vertices lie in \(B\), each contributing at least
one missing incidence. Both bounds imply the assertion.
\end{proof}

\begin{prop}
\label{prop:global-deficit}
For a finite \(Y\subseteq U_\omega\), let \(A\) be the graph
on \(Y\) with all its internal enabled edges. Then
\begin{equation}
\label{eq:global-deficit}
 d\abs Y-2\abs{E(A)}\ge(c/2)\abs Y.
\end{equation}
\end{prop}

\begin{proof}
The local inequalities cannot be summed over copies, since a vertex
can lie in several of them. We estimate instead
\(b_1(A)=\dim_{\F_2}Z_1(A;\F_2)\).

\emph{Elimination of cycle coordinates.}
Only finitely many coordinates of the algebraic direct sum
\eqref{eq:cycles} occur in a basis of \(\mathcal L=Z_1(A;\F_2)\).
Root \(\TildeX\) at a group vertex and list these copies
\(P_1,\ldots,P_N\) in nonincreasing order of center distance from
the root, breaking ties arbitrarily. With \(\pr_P\) the coordinate
projection, set
\[
 \mathcal L_j=\{z\in\mathcal L:\pr_{P_i}z=0\text{ for }i<j\}.
\]
Then \(\mathcal L_1=\mathcal L\), \(\mathcal L_{N+1}=0\), and
\begin{equation}
\label{eq:elimination}
 b_1(A)=\sum_{j=1}^N\dim\pr_{P_j}(\mathcal L_j).
\end{equation}
For \(P=P_j\) put \(D_P=B_P\cup(A\cap P)\). We claim
\[
 \pr_P(\mathcal L_j)\subseteq Z_1(D_P;\F_2).
\]
A projected cycle need not be the restriction of the original
chain to \(P\). But any projected edge absent from \(A\) must
cancel with an edge in another \emph{remaining} copy. Both endpoints
are then in \(B_P\) by \eqref{eq:overlap}, so the edge lies in
\(B_P\) by inducedness. This proves the claim. If \(P\) is valid,
then \(Y\cap P=\varnothing\), and \(D_P=B_P\) contributes zero.

\emph{Attachments to the tree.}
Suppose \(P\) is invalid and put \(\sigma=\sigma(P)\).
For each connected component \(C\) of \(D_P\) after deletion
of the vertices of \(B_P\), write \(\ell_C\) for the number of
edges from \(C\) to the tree. Contracting the tree gives
\begin{equation}
\label{eq:attachment-rank}
 b_1(D_P)=\sum_C\big(b_1(C)+\max(0,\ell_C-1)\big).
\end{equation}
The first attachment, if any, joins two components, and each
subsequent edge adds one to the rank.

Every enabled copy edge between vertices of \(C\) belongs to \(C\).
If \(C\) has a cycle, then \(\abs C\ge\sigma\).
Lemma~\ref{lem:local-deficit} therefore gives
\[
 b_1(C)=\abs{E(C)}-\abs C+1
 \le (d/2-1-c/2+1/\sigma)\abs C .
\]
For an acyclic component this upper bound also holds since its
coefficient is positive.

Two distinct attachments form a simple cycle together with a
shortest path between their endpoints in \(C\) and the tree path
between their endpoints in \(B_P\). Either path may have length
zero, but not both by simplicity. The tree path has length at most
\(\sigma/8\), since the ball has radius at most \(\sigma/16\).
Consequently the endpoints in \(C\) have intrinsic distance in
\(C\) at least
\[
 \sigma-\sigma/8-2>\sigma/2.
\]
In particular the outside endpoints are distinct. If \(\ell_C\ge2\),
the intrinsic radius-\(\lfloor\sigma/4\rfloor\) balls in \(C\)
about them are pairwise disjoint. Each has more than \(\sigma/4\)
vertices along a shortest path to another endpoint. Hence
\(\max(0,\ell_C-1)\le4\abs C/\sigma\), including the cases
\(\ell_C=0,1\).

\emph{Summing over disjoint sets.}
Since \(5/\sigma<c/4\), \eqref{eq:attachment-rank} yields
\[
 b_1(D_P)\le (d/2-1-c/4)\abs{(Y\cap P)\setminus B_P}.
\]
If \(j<k\), the whole intersection \(P_j\cap P_k\) lies in
\(B_{P_j}\), even for tied centers. The exterior sets on the
right are therefore pairwise disjoint subsets of \(Y\).
Applying \eqref{eq:elimination}, we get
\(b_1(A)\le(d/2-1-c/4)\abs Y\).
Now \(\abs{E(A)}=\abs Y-\#\pi_0(A)+b_1(A)\), which implies
\eqref{eq:global-deficit}. Empty coordinate families, isolated
vertices and empty \(Y\) are included.
\end{proof}

\subsection{Norm convergence}

\begin{prop}
\label{prop:gap}
Put \(\epsilon=\min\{\rho,c^2/(8d)\}\). For every \(\omega\)
the kernel of \(\pi_\omega(T)\) consists of the Hilbert direct
sum of the constant lines on the valid copies. On its orthogonal
complement \(\pi_\omega(T)\ge\epsilon I\). In particular
\begin{equation}
\label{eq:gap}
 \spec_{C_r^*(H)}(T)\subseteq\{0\}\cup[\epsilon,2d].
\end{equation}
\end{prop}

\begin{proof}
On \(U=U_\omega\) put \(q(x)=d-\deg_\omega(x)\). For a finitely
supported \(\xi\) on \(U\) the energy is
\[
 \mathcal E(\xi)=\langle\pi_\omega(T)\xi,\xi\rangle
 =\sum_{xy}\abs{\xi(x)-\xi(y)}^2+\sum_{x\in U}q(x)\abs{\xi(x)}^2,
\]
where the first sum counts each enabled unoriented edge of \(U\)
once. The deficit in \eqref{eq:global-deficit} is the enabled edge
boundary plus the sum of \(q\) on the set. Put \(a(x)=\abs{\xi(x)}\).
Integrate that inequality over the level sets
\(\{x:a(x)^2>t\}\) for \(t\ge0\). Cauchy--Schwarz gives
\begin{align*}
 (c/2)\norm{\xi}^2
 &\le \sum_{xy}\abs{a(x)^2-a(y)^2}+\sum_x q(x)a(x)^2\\
 &\le \mathcal E(\xi)^{1/2}
 \left(\sum_{xy}(a(x)+a(y))^2+\sum_x q(x)a(x)^2\right)^{1/2}\\
 &\le\mathcal E(\xi)^{1/2}\sqrt{2d}\,\norm{\xi}.
\end{align*}
Indeed, \(\abs{a(x)-a(y)}\le\abs{\xi(x)-\xi(y)}\), and the
second squared factor is at most
\(\sum_x(2\deg_\omega(x)+q(x))a(x)^2\).
Dividing for \(\xi\ne0\) and squaring gives the bound \(c^2/(8d)\).
It holds on all of \(\ell^2(U)\) by density.

On each valid copy the operator is the graph Laplacian and the gap
off constants is at least \(\rho\). The estimates are uniform, so
orthogonal sums preserve them, including for infinitely many valid
copies or empty \(U\). Faithfulness of the direct sum of the regular
representations gives \eqref{eq:gap}.
\end{proof}

\begin{cor}
\label{cor:projection}
The kernel projection \(b\) of \(T\) belongs to \(C_r^*(H)\), and
\[
 b=\lim_{m\to\infty}\left(1-\frac{T}{2d}\right)^m,\qquad
 \left\lVert\left(1-\frac{T}{2d}\right)^m-b\right\rVert
 \le \left(1-\frac{\epsilon}{2d}\right)^m.
\]
\end{cor}

\begin{proof}
The polynomial is one at zero and bounded by the stated error on
\([\epsilon,2d]\). The indicator of zero is continuous on the
spectrum, so the assertion follows by continuous functional calculus.
\end{proof}

\section{The trace and the assembly image}
\label{sec:trace}

\begin{prop}
\label{prop:trace}
For the projection in Corollary~\ref{cor:projection} one has
\begin{equation}
\label{eq:trace-series}
 \tau_H(b)=\sum_{i\ge1} p^{-k_i}.
\end{equation}
\end{prop}

\begin{proof}
Let \(m_\Omega\) be Haar probability on \(\Omega\). The canonical
trace on \(C_r^*(H)\) is
\[
 \tau_H(B)=\int_\Omega
 \langle\pi_\omega(B)\delta_1,\delta_1\rangle\,dm_\Omega(\omega).
\]
Indeed a nonidentity \(\Gamma\)-shift has zero diagonal at the
identity. For the identity shift, integration annihilates every
nontrivial character of \(V\). This proves the formula on \(\C[H]\);
norm continuity gives it on the completion.

By Proposition~\ref{prop:gap}, the diagonal of \(\pi_\omega(b)\)
at the identity vanishes unless the identity belongs to a valid
copy. On a valid copy of type \(i\) the normalized constant vector
has squared modulus \(1/n_i\) there. Exactly \(n_i\) possible
translates of type \(i\) contain the identity, indexed by
\(\phi_i(x)^{-1}\) as \(x\) runs through the source vertices.
Proposition~\ref{prop:injection} distinguishes these elements, and
Corollary~\ref{cor:cycles} distinguishes the copies. The events
of validity are pairwise disjoint over all these indices, including
different types. Lemma~\ref{lem:marginals} and nonnegative summation
therefore give
\[
 \tau_H(b)=\sum_{i\ge1} n_i\frac1{n_i}p^{-k_i}.
\]
No independence between restrictions on different copies is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scalar}]
Take \(H\) and \(T\) from \eqref{eq:group} and \eqref{eq:operator}.
Substituting \eqref{eq:constants} into Proposition~\ref{prop:gap}
gives \(\epsilon=1/19{,}200{,}000{,}000\).
By Corollary~\ref{cor:projection},
\[
 \norm{(1-T/12)^m-b}\le (1-1/230{,}400{,}000{,}000)^m .
\]
Write \(s=\tau_H(b)\), \(q_m=p^{k_m}\) and
\(a_m=\sum_{i\le m}p^{k_m-k_i}\). Since \(a_m\equiv1\pmod p\),
the fractions \(a_m/q_m\) are reduced. By \eqref{eq:trace-series}
and Lemma~\ref{lem:graphs},
\begin{equation}
\label{eq:liouville}
 0<s-a_m/q_m
 \le \frac{p}{p-1}p^{-k_{m+1}}<q_m^{-m}.
\end{equation}
If \(s\) were a root of a nonzero integer polynomial \(F\) of
degree \(r\), the distinct partial sums would eventually avoid its
finitely many roots. Both \(s\) and the partial sums lie in \([0,1]\).
Clearing denominators and applying the mean value theorem gives
\[
 1\le q_m^r\abs{F(a_m/q_m)}
 \le \max_{[0,1]}\abs{F'}\,q_m^{r-m},
\]
which is impossible for large \(m\). Thus \(s\) is transcendental.

The auxiliary crossed product represents the reduced algebra of
the entire group \(H\). The coefficient in \(\mu_0^H\) is
\(\C\) with the trivial action. By Assumption~\ref{hyp:trace},
no nonzero multiple of \([b]\) lies in the image, since its trace
would be a nonzero integer multiple of \(s\). On rationalizing,
the pairing \(x\otimes q\mapsto q\tau_{H,*}(x)\) takes rational
values on the image and the value \(s\) on \([b]\otimes1\).
\end{proof}

\part{Simultaneous traces and commutative subalgebras}
\section{Passing to one two-generated group}
\label{sec:two-generators}

We use the embedding theorem of Higman, B.~H.~Neumann and
H.~Neumann \cite{HNN49}. We include the short construction to
specify how the different projections enter one reduced algebra.

\begin{lem}
\label{lem:two-generators}
Every countable group \(A\) embeds in a group generated by two
elements.
\end{lem}

\begin{proof}
Use the unrestricted group \(A^{\Z}\) of all functions with
pointwise multiplication. Let \(z\) act by
\((zfz^{-1})(n)=f(n-1)\). For \(a\in A\), put \(f_a(n)=a\)
for \(n\ge0\) and \(f_a(n)=1\) otherwise. In the countable
subgroup
\[
 B=\langle z,f_a:a\in A\rangle\ \le\ A^{\Z}\rtimes\langle z\rangle
\]
we have \([f_a,z]=\delta_0(a)\), where
\([u,v]=uvu^{-1}v^{-1}\) and \(\delta_0(a)\) takes value \(a\)
at zero and \(1\) elsewhere. Thus \(A\) embeds in \([B,B]\).

Enumerate \(B\) as \(b_0,b_1,\ldots\), and take another shift \(t\)
on \(B^{\Z}\) with the same convention. Define \(f(2^i)=b_i\)
for \(i\ge0\) and \(f(n)=1\) elsewhere. Put
\[
 G=\langle t,f\rangle\ \le\ B^{\Z}\rtimes\langle t\rangle,\qquad
 f_i=t^{-2^i}f t^{2^i}.
\]
For \(i\ne j\) the supports of \(f_i,f_j\) can meet only at zero.
Indeed, \(2^\ell-2^m=2^i-2^j\ne0\) determines the smaller
exponent by the power of two dividing this integer, and then
determines the other exponent and the order. Thus
\([f_i,f_j]=\delta_0([b_i,b_j])\). All of \([B,B]\) embeds
in this one coordinate of \(G\). The two ambient function groups
need not be countable, whereas both \(B\) and \(G\) are countable.
\end{proof}

\begin{lem}
\label{lem:transport}
For any sequence \((H_j)\) of countable groups there is a
two-generated group \(G\) and unital trace-preserving embeddings
\[
 \iota_j:C_r^*(H_j)\longrightarrow C_r^*(G)
\]
with commuting ranges. For any finite \(E\) and \(a_j\in C_r^*(H_j)\),
\begin{equation}
\label{eq:independence}
 \tau_G\left(\prod_{j\in E}\iota_j(a_j)\right)
 =\prod_{j\in E}\tau_{H_j}(a_j).
\end{equation}
The embeddings preserve the spectra and, on the group rings,
the coefficients and the cardinalities of supports.
\end{lem}

\begin{proof}
Apply Lemma~\ref{lem:two-generators} to the restricted direct sum
\(A=\bigoplus_j H_j\). For a subgroup \(L\le G\) the restriction
of the left regular representation of \(G\) to \(L\) is a direct
sum of copies of the left regular representation of \(L\), one
on each right coset \(Lg\). This gives the isometric inclusion
of the reduced algebras, and the same decomposition gives equality
of spectra. The identity coefficient is unchanged. In \(A\), a
product of elements from distinct factors is the identity precisely
when each factor is the identity. Linearity gives
\eqref{eq:independence} on the group rings, and norm density gives
it on their completions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Take \(H_j=H\) for the group in Theorem~\ref{thm:scalar}
and put
\[
 P_m=\prod_{j=1}^m\iota_j(b)\quad(m\ge1).
\]
The projections decrease with \(m\), and
\(\tau_G(P_m)=s^m\) by \eqref{eq:independence}. If a finite
rational combination of their classes is in the rationalized
assembly image for \(G\), then its trace is rational by
Assumption~\ref{hyp:trace}. The transcendence of \(s\) forces
every coefficient of that combination to be zero. No injectivity
assertion for the maps on \(K_0\) induced by the subgroup
inclusions is needed.

For the reverse dimension bound, a separable unital \(C^*\)-algebra
has countable \(K_0\). Indeed, in each matrix algebra projections
at distance less than one are unitarily equivalent: the polar
unitary of \(qp+(1-q)(1-p)\) conjugates \(p\) to \(q\), since
this intertwiner differs from \(1\) by \((q-p)(2p-1)\).
Equivalence classes are thus open in a second countable space.
Take the countable union over matrix sizes and form differences.
Apply this to \(C_r^*(G)\).
\end{proof}

\begin{rem}
The same countability argument shows that no one countable group
realizes all the individual trace values in \([0,1]\) on projections.
Thus the order of the quantifiers in Theorem~\ref{thm:simultaneous}
is necessary.
\end{rem}

\section{Binary subseries in rational group rings}
\label{sec:dyadic}

For the simultaneous assertion we shall produce every sufficiently
small trace by operators of uniformly bounded support and with
one common denominator. This is the part of the argument where we
use a graph of each order \(2k\). We follow the binary construction
of \cite[\S\S3,5--8]{Yu26}, with the degree and expansion estimates
of Proposition~\ref{prop:finite-graphs}.

\subsection{Labelling without passing to a sparse subsequence}

For every sufficiently large \(k\) let \(\Theta_k\) be a graph of
order \(n_k=2k\) given by Proposition~\ref{prop:finite-graphs},
with girth \(\sigma_k\). Keep \(M,\lambda\) as in
\eqref{eq:geometric-constants}. Start at \(K_0\) large enough
that \(\sigma_k>3M\) for every \(k\ge K_0\).
Put \(h_k=\lfloor\lambda\sigma_k\rfloor\). The integers \(h_k\)
need not be distinct.

\begin{lem}
\label{lem:dense-label}
There is a single finite alphabet \(S'\) and a reduced labelling
of all the \(\Theta_k\), \(k\ge K_0\), satisfying
Definition~\ref{def:long-paths}.
\end{lem}

\begin{proof}
Put \(B=6^{4M}\), \(C=6B\). If \(h_k=h\), then
\[
 2k=n_k\le6^{2\sigma_k}\le B^h .
\]
Thus at most \(B^h\) indices have the same floor \(h\). Order the
graphs by nondecreasing floor, breaking ties by index. Each graph
has only finitely many predecessors.

Use \eqref{eq:alphabet} with \(L=256BC\) and \(J=C^6\), calling
the resulting alphabet \(S'\). The estimate \(C^h\) for the
number of oriented simple paths at the indicated length is
unchanged. In the first-coordinate argument of
Proposition~\ref{prop:labelling}, a forbidden event of length \(h\)
has probability at most \((256B)^{-h}\). Give it weight
\((48B)^{-h}\). Counting the earlier indices separately, the
sum of neighboring weights is at most
\[
 h\sum_{r\ge1}B^r r\left(\frac{12}{48B}\right)^r
 =\frac{4h}9.
\]
Thus the product bound in Lemma~\ref{lem:local} is at least
\((48B)^{-h}\exp(-8h/9)>(256B)^{-h}\). The proper coloring
and the third-coordinate argument are within a single graph
and need no change. The comparison of initial words at the
smaller floor applies also to equal floors.
\end{proof}

\subsection{Codes of a prescribed binary dimension}

Choose \(m\ge1\) with \(2^m-1\ge\binom{2\abs{S'}}6\). Set
\begin{equation}
\label{eq:binary-constants}
 \begin{split}
 E&=\F_2^m,\qquad
 \eta'=\frac{1}{100m},\qquad
 c'=\frac{\kappa\eta'}2=\frac{1}{20{,}000m},\\
 \epsilon_*&=\min\{\rho,(c')^2/48\}
            =\frac{1}{19{,}200{,}000{,}000m^2}.
 \end{split}
\end{equation}
Here \(\kappa=1/100\) and \(\rho=1/120{,}000\).
Only now choose \(K\ge\max(2,K_0)\) so that for \(k\ge K\)
\[
 n_k>100,\qquad
 \sigma_k>\max(16,3M,20/c')
\]
and every ball in \(\Theta_k\) of radius at most \(\sigma_k/16\)
is an induced tree on fewer than \(\eta'n_k\) vertices. This is
possible by \eqref{eq:expander-input} and the tree comparison in
Lemma~\ref{lem:graphs}. We use the labels already chosen.

Assign a different nonzero element of \(E\) to each six-element
subset of \((S')^{\pm1}\). As before, the assigned element permits
that set of letters and all unused symbols permit none. Denote
the resulting decoder by \(\mathcal J\) and the prescribed word
on \(\Theta_k\) by \(w_k\). The weight of a word counts its
nonzero \emph{vertices}, not its nonzero binary entries.

\begin{lem}
\label{lem:binary-code}
For \(k\ge K\), there is a binary subspace
\(C_k\subseteq E^{\Theta_k}\) of dimension exactly \(k\)
containing \(w_k\), such that every nonzero word of \(C_k\)
or \(C_k^\perp\) has weight greater than \(\eta'n_k\).
\end{lem}

\begin{proof}
Use the dot product on the \(mn\) binary coordinates, where
\(n=n_k=2k\). In the proof of Lemma~\ref{lem:codes} the two
probability bounds become \(2^{k-mn}\) and \(2^{1-k}\).
The first bound is for vectors off the prescribed line, and
that line has no nonzero word of small weight. The number
of words of weight at most \(\eta'n\) is bounded by
\[
 \sum_{j\le\eta'n}\binom nj(2^m-1)^j
 \le 2^{n(H_2(\eta')+m\eta')}<2^{n/4}.
\]
Indeed \(H_2(\eta')\le H_2(1/100)<0.09\) and \(m\eta'=1/100\).
The union bound is at most \(2^{-n/4}+2^{1-n/4}<1\).
\end{proof}

\subsection{The common interval of traces}

\begin{prop}
\label{prop:small-traces}
Put
\[
 \delta=2^{1-K},\qquad S_0=1+2\abs{S'}\,2^{2m}.
\]
For each \(q\in[0,\delta]\) there are a finitely generated group
\(H_q\) and \(D_q=D_q^*\in\Q[H_q]\) such that
\begin{align*}
 \spec(D_q)&\subseteq\{0\}\cup[\epsilon_*,12],
 &\tau_{H_q}\big(\one_{\{0\}}(D_q)\big)&=q,\\
 \abs{\supp D_q}&\le S_0,
 &2^{2m}D_q&\in\Z[H_q].
\end{align*}
All three constants \(\delta,S_0,\epsilon_*\) are independent of \(q\).
\end{prop}

\begin{proof}
For \(q=0\) take the identity in the trivial group. Otherwise
choose \(A\subseteq\{K,K+1,\ldots\}\) with
\(q=\sum_{k\in A}2^{-k}\), using all indices for \(q=\delta\).
Use the presentation \eqref{eq:presentation} on \(S'\)
with the relators of the graphs \(\Theta_k\), \(k\in A\),
\emph{only}. Call this group \(\Gamma_A\). The long path property
is inherited by restriction. Propositions~\ref{prop:injection}
and~\ref{prop:overlap} and Corollary~\ref{cor:cycles} apply
to this presentation: their proofs use no separation of the girths,
and the balls now have fewer than \(\eta'\abs P\) vertices.
In particular we use no inclusion between groups for distinct sets
of indices.

Transport the codes to copies and put
\[
 W_A=\sum_P C_P^\perp\subset E^{(\Gamma_A)},\quad
 V_A=E^{(\Gamma_A)}/W_A,\quad H_q=V_A\rtimes\Gamma_A .
\]
The generator lifts and the \(m\) coordinate vectors at the
identity generate \(H_q\). The argument of
Lemma~\ref{lem:marginals} gives \(W_A\cap E^P=C_P^\perp\):
a nonzero dual word on a farthest other copy has a surviving
symbol outside its overlap ball. For a character of \(V_A\),
write \(X_\omega(h)\in E\) for the unique vector giving the
character on the coordinate at \(h\) by
\(a\mapsto(-1)^{a\cdot X_\omega(h)}\). The same extension of
linear functionals proves that the restriction to \(P\) is
uniform on \(C_P\). Thus a prescribed word of type \(k\)
occurs with probability \(2^{-k}\).

For \(a\in E\) denote by \(v(a)\) the group unitary associated
to the class of \(a\) in the identity coordinate. If
\(E_s=\{a\in E:s\in\mathcal J(a)\}\), define
\begin{equation}
\label{eq:walsh-operator}
 \begin{split}
 f_s&=2^{-m}\sum_{\xi\in E}
          \left(\sum_{a\in E_s}(-1)^{\xi\cdot a}\right)v(\xi),\\
 D_q&=6I-\sum_{s\in(S')^{\pm1}} f_s u_s f_{s^{-1}}.
 \end{split}
\end{equation}
Finite Fourier orthogonality makes \(f_s\) the indicator that the
identity symbol permits \(s\). It has support of size at most
\(2^m\) and coefficients in \(2^{-m}\Z\), giving both arithmetic
bounds on \(D_q\).

The regular representations \eqref{eq:regular} give the same
two endpoint tests as in Definition~\ref{def:enabled}. An invalid
copy has more than \(\eta'\abs P\) discrepancies, each deleting
at least one prescribed incidence. Thus Lemma~\ref{lem:local-deficit}
holds with \(c'\). In Proposition~\ref{prop:global-deficit},
the inequality \(5/\sigma(P)<c'/4\) now holds by the choice of \(K\).
Neither its proof nor the argument of Proposition~\ref{prop:gap}
uses the scalar field of the codes. They give a common gap of
\(\epsilon_*\), also for finite \(A\). Finally
Proposition~\ref{prop:trace} counts exactly \(n_k\) translates of
type \(k\) through the identity, each contributing \(1/n_k\)
on its event of probability \(2^{-k}\). The trace of the kernel
projection is therefore \(q\).
\end{proof}

\section{Prescribed values and optimal support}
\label{sec:prescribed}

\subsection{A finite factor}

We use a variant of the interpolation in \cite[\S9]{Yu26}.
We choose the size of the finite group as a function of the
distance from \(1\). This keeps the desired projection a kernel
projection, including for parameters close to \(1\).

\begin{proof}[Proof of Theorem~\ref{thm:simultaneous}]
Let \(0\le r<1\). Choose the least power of two \(N\) with
\(N\ge1/(\delta(1-r))\), and put
\begin{equation}
\label{eq:interpolation}
 a=\lfloor Nr\rfloor,\qquad q=\frac{Nr-a}{N-a}.
\end{equation}
Then \(0\le a<N\), \(N-a\ge1/\delta\) and
\(0\le q<1/(N-a)\le\delta\).
Take \(D_q\) as in Proposition~\ref{prop:small-traces} and
put \(p_q=\one_{\{0\}}(D_q)\). In the elementary abelian group
\(F=\F_2^{\log_2 N}\) the projections
\[
 e_\chi=\frac1N\sum_{x\in F}\chi(x)x,\qquad\chi\in\widehat F,
\]
are mutually orthogonal, sum to \(1\) and have trace \(1/N\).
They have rational coefficients since the characters have values
in \(\{1,-1\}\).

Let \(e\) be the sum of any \(a\) of these projections, with
\(e=0\) if \(a=0\). In \(\Q[F\times H_q]\) use the operator
\[
 R_r=(1-e)\otimes D_q .
\]
In the \(e\)-summand it is zero, and the other \(N-a\) Fourier
blocks are copies of \(D_q\). Thus it has the required spectrum,
and its kernel projection is
\[
 P_r=e\otimes1+(1-e)\otimes p_q,\qquad
 \tau_{F\times H_q}(P_r)=\frac{a+(N-a)q}{N}=r .
\]
In particular the gap \(\epsilon_*\) is unaffected by \(N\).
Moreover,
\[
 \abs{\supp R_r}\le NS_0,\qquad
 \operatorname{den}(R_r)\le N2^{2m},\qquad
 N<\frac2{\delta(1-r)} .
\]
For \(r=1\) take the zero operator in the trivial group. For
\(r=0\) one can also use the identity there.

Make this construction for each \(t_j\) separately, including
different copies of the group for repeated values. Apply
Lemma~\ref{lem:transport} once to the resulting countable family.
The images of the \(R_{t_j}\) give the \(T_j\) of
\eqref{eq:uniform-spectrum}. Their kernel projections are the
images of the \(P_{t_j}\) by continuous functional calculus.
Equation~\eqref{eq:independence} gives \eqref{eq:product-law}.
The upper bounds in \eqref{eq:sharp-support} and
\eqref{eq:sharp-den} follow with \(D=2S_0/\delta\), since
\(S_0\ge2^{2m}\).

For the converse, let \(T=\sum a_g g\ne0\) belong to the complex
group ring of any discrete group. Let \(P\) be its kernel
projection in the group von Neumann algebra, \(r=\tau(P)\)
and \(l=\abs{\supp T}\). Since \(T^*T\le\norm T^2(1-P)\),
\begin{align*}
 0<\sum_g\abs{a_g}^2
 &=\tau(T^*T)\le(1-r)\norm T^2\\
 &\le(1-r)\left(\sum_g\abs{a_g}\right)^2
 \le(1-r)l\sum_g\abs{a_g}^2 .
\end{align*}
This proves the support lower bound without assuming positivity
or a gap. For \(0\le T\le12I\) with rational coefficients,
the identity coefficient satisfies
\[
 0<a_1=\tau(T)\le12(1-r).
\]
Thus its denominator alone is at least \(1/(12(1-r))\). This
proves the remaining lower bound.
\end{proof}

The averages of Example~\ref{ex:average} attain the lower
bound in \eqref{eq:sharp-support}.

\subsection{Classes detected by the trace}

For any finite \(E\), the trace of the projection
\(\prod_{j\in E}b_j\) is \(\prod_{j\in E}t_j\). In particular
the span of the classes of these projections in \(\mathcal D(G)\)
has dimension at least
\begin{equation}
\label{eq:rank-products}
 \dim_{\Q}\operatorname{span}_{\Q}
 \left\{\left(\prod_{j\in E}t_j\right)+\Q:
                 \varnothing\ne E\subset\N,\ \abs E<\infty\right\}
 \quad\text{in }\R/\Q
\end{equation}
under Assumption~\ref{hyp:trace}. This applies to the one group
realizing the sequence. For example, with \(n\) algebraically
independent parameters the first \(n\) coordinates give at least
\(2^n-1\) independent classes. If all the parameters are repeated
infinitely often, every monomial of positive degree in them occurs
as the trace of such a projection, using different indices for
different factors of a power.

\section{Commutative subalgebras with prescribed trace}
\label{sec:measures}

\subsection{Clopen partitions}

We first prove Theorem~\ref{thm:measures} when \(X\) has a basis
of clopen sets. Choose a countable such basis. Starting from
\(\{X\}\), split every atom of the current partition by the next
basis member, omitting empty parts. We obtain a sequence of
refining finite clopen partitions. Each clopen set is a union of
atoms at one finite stage by compactness. We label an atom by
its vertex \(v\) in this tree and denote it by \(U_v\).

At a vertex with two children \(v0,v1\), put
\[
 t_v=\frac{\nu(U_{v1})}{\nu(U_v)}\in(0,1).
\]
Apply Theorem~\ref{thm:simultaneous} to all such vertices at once,
padding a finite list with zeros. Denote its operators and projections
by \(T_v,b_v\). Starting with \(P_X=1\), define
\begin{equation}
\label{eq:conditional}
 P_{v1}=P_v b_v,\qquad P_{v0}=P_v(1-b_v)
\end{equation}
at a split, and keep \(P_v\) unchanged in a one-child step.
Each \(P_v\) is a product of decisions at its strict ancestors.
Equation~\eqref{eq:product-law} therefore gives
\(\tau_G(P_v)=\nu(U_v)\) by induction. Children of a vertex
give orthogonal projections adding up to its projection.
Consequently the assignments \(\one_{U_v}\mapsto P_v\)
are consistent unital \(*\)-homomorphisms on the finite
partition algebras. They are isometric, since each nonempty atom
has positive mass and hence a nonzero image. Their union is
uniformly dense in \(C(X)\). This proves the embedding and trace
assertions in this case.

\begin{lem}
\label{lem:cut}
Every clopen projection in the preceding construction is the
spectral cut in Theorem~\ref{thm:measures}.
\end{lem}

\begin{proof}
Such a projection is a Boolean function of finitely many
\(b_1,\ldots,b_l\), after reindexing. For the corresponding
function \(f:\{0,1\}^l\to\{0,1\}\) use the polynomial
\[
 P(x)=\sum_{f(\alpha)=1}
        \prod_{\alpha_i=1}x_i\prod_{\alpha_i=0}(1-x_i).
\]
For \(x\in[0,1]^l\), this is the probability of \(f=1\)
for independent bits with biases \(x_i\). For each fixed
\(\beta\in\{0,1\}^l\), the union bound gives
\[
 0\le P(x)\le1,\qquad
 \abs{P(x)-f(\beta)}\le\sum_i\abs{x_i-\beta_i}.
\]
Choose \(n\) with \(l(1-\epsilon_*/12)^n<1/4\) and set
\[
 z_i=(1-T_i/12)^n,\qquad D_U=P(z_1,\ldots,z_l)\in\Q[G].
\]
In the commutative algebra generated by \(1,T_1,\ldots,T_l\),
at each character the \(z_i\) are in \([0,1]\) and differ
from the corresponding \(b_i\) by at most
\((1-\epsilon_*/12)^n\). Thus \(D_U\) takes values in
\([0,1/4]\) where the clopen projection vanishes and in
\([3/4,1]\) where it equals one. This proves the equality of
projections by functional calculus in this same commutative
algebra. For constant functions use \(0\) or \(1\) directly.
\end{proof}

\subsection{Passage to compact metrizable spaces}
\label{sec:branch-space}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:measures}]
Choose a compatible metric on \(X\). Start with the compact set
\(X\) and cover it by finitely many nonempty compact subsets
of diameter at most \(1/2\). At each further level \(j\) cover
every set in level \(j-1\) by finitely many compact subsets of
diameter at most \(2^{-j}\) contained in it. Such covers are
obtained by intersection with closed balls. The space \(Y\)
of infinite branches of this tree is a closed subspace of the
product of the finite levels. It is compact metrizable and has
a clopen basis. Every branch has a unique intersection point; this
defines a continuous surjection \(\pi:Y\to X\).

To lift \(\nu\), choose for each \(x\) the first child containing
\(x\) at each step in some fixed order. The resulting section
\(s:X\to Y\) is Borel: the inverse image of each cylinder is a
finite Boolean combination of closed sets. Put \(\eta=s_*\nu\)
and let \(Y_0\) be its support. As \(Y\) has a countable base,
\(\eta(Y_0)=1\). The compact set \(\pi(Y_0)\) has full
\(\nu\)-measure and thus equals \(X\). Compose the pullback along
\(\pi|_{Y_0}\) with the preceding embedding for \((Y_0,\eta)\).
This is a unital isometric embedding with the required trace.
The inverse image of a clopen is clopen, so Lemma~\ref{lem:cut}
also applies.
\end{proof}

\begin{rem}
The spectral cut of Lemma~\ref{lem:cut} need not be presented
as a kernel of a rational operator. The kernel assertion of
Theorem~\ref{thm:simultaneous} concerns the separate coordinates.
All the assertions about measured spaces hold simultaneously for
any countable collection of them, by enumerating the union of the
lists of splits and using one group.
\end{rem}

\subsection{Locally constant functions and the cokernel}

Let \(\operatorname{LC}(X,\Q)\) denote the locally constant
rational functions. The construction associates to them classes
in \(K_0(C_r^*(G))\otimes_{\Z}\Q\), by
\[
 \sum_i a_i\one_{U_i}\longmapsto
       \sum_i [\iota(\one_{U_i})]\otimes a_i ,
\]
where \((U_i)\) is a finite clopen partition and scalars act on the
tensor product. Refinement gives the same class by orthogonal
additivity. The unit class belongs to the assembly image. Indeed,
on the free orbit \(G\), take the even multiplication representation
of \(C_0(G)\) on \(\ell^2(G)\) with operator zero. The representation
is by compact operators and carries the left regular action.
On descent, the cutoff projection for \(\one_{\{1\}}\) has only
the identity coefficient, and cuts the descended module
\(\ell^2(G)\otimes C_r^*(G)\) down to
\(\C\delta_1\otimes C_r^*(G)\). This gives \([1]\) after mapping
the orbit to \(\EG G\).

We obtain a linear map
\begin{equation}
\label{eq:cylinder-k}
 \Phi:\operatorname{LC}(X,\Q)/\Q\one\longrightarrow\mathcal D(G).
\end{equation}
Under Assumption~\ref{hyp:trace} its composite with the trace
modulo \(\Q\) is integration modulo \(\Q\).

\begin{cor}
\label{cor:locally-constant}
For every nonempty compact metrizable space \(X\) with a clopen
basis one can choose a full-support probability so that
\eqref{eq:cylinder-k} is injective under Assumption~\ref{hyp:trace}.
\end{cor}

\begin{proof}
Use the partitions above and choose algebraically independent
numbers in \((0,1)\) over \(\Q\) at the proper splits. This can
be done successively since the field generated by finitely many
previous choices, and the real numbers algebraic over it, are
countable. Starting with mass one, use these numbers and their
complements as the two conditional masses. The compatible integrals
on the partition algebras define a norm-one positive functional on
their union and hence on \(C(X)\). Its probability measure has
full support because each nonempty atom has positive mass.

The integral of a function with rational values on one finite
partition is a rational polynomial in finitely many split
parameters. If the integral is rational, the polynomial must
be identically that constant. For any chosen atom of the partition,
set the split parameters along its path to zeros and ones so that
all mass reaches it. This specialization recovers its value.
Thus every atom has the same value, proving the assertion by
the trace computation. The argument includes a singleton, where
the domain is zero.
\end{proof}

\begin{theindex}
\item \emph{adjustable side}, \pageref{lem:adjustable}
\item \emph{alphabet}, \pageref{eq:alphabet}, \pageref{lem:dense-label}
\item \emph{assembly map}, \pageref{hyp:trace}
\subitem rational cokernel, \pageref{thm:rank}, \pageref{eq:rank-products}
\subitem trace of the image, \pageref{hyp:trace}
\item \emph{attachment rank}, \pageref{eq:attachment-rank}
\item \emph{avoidance estimate}, \pageref{eq:avoidance}
\indexspace
\item \emph{binary subseries}, \pageref{prop:small-traces}
\item \emph{branch space}, \pageref{sec:branch-space}
\item \emph{bridge}, \pageref{prop:injection}, \pageref{lem:filling}
\indexspace
\item \emph{canonical trace}, \pageref{hyp:trace}, \pageref{prop:trace}
\item \emph{Cayley graph}, \pageref{eq:presentation}
\item \emph{clopen partition}, \pageref{sec:measures}
\item \emph{code}, \pageref{lem:codes}
\subitem binary dimension, \pageref{lem:binary-code}
\subitem dual distance, \pageref{lem:codes}
\item \emph{conditional probability}, \pageref{eq:inflation}, \pageref{eq:conditional}
\item \emph{coned graph}, \pageref{lem:adjustable}
\item \emph{copy}, \pageref{lem:adjustable}
\subitem valid, \pageref{def:enabled}
\item \emph{cycle space}, \pageref{eq:cycles}
\subitem elimination of coordinates, \pageref{eq:elimination}
\indexspace
\item \emph{deficit}, \pageref{lem:local-deficit}, \pageref{prop:global-deficit}
\item \emph{denominator}, \pageref{eq:sharp-den}, \pageref{sec:prescribed}
\item \emph{diagram}, \pageref{sec:diagrams}
\subitem arc count, \pageref{eq:diagram}
\subitem exterior lift, \pageref{prop:injection}
\indexspace
\item \emph{edge boundary}, \pageref{eq:smallcut}
\item \emph{enabled graph}, \pageref{def:enabled}
\item \emph{expander}, \pageref{prop:finite-graphs}, \pageref{lem:graphs}
\newpage
\item \emph{finite abelian factor}, \pageref{eq:interpolation}
\item \emph{finite marginal}, \pageref{eq:pattern}
\item \emph{Fourier transform}, \pageref{eq:operator}, \pageref{eq:walsh-operator}
\indexspace
\item \emph{girth}, \pageref{prop:finite-graphs}, \pageref{lem:dense-label}
\indexspace
\item \emph{independent projections}, \pageref{eq:product-law}, \pageref{eq:independence}
\item \emph{intrinsic ball}, \pageref{prop:overlap}
\indexspace
\item \emph{kernel projection}, \pageref{cor:projection}
\item \emph{labelling}, \pageref{prop:labelling}, \pageref{lem:dense-label}
\item \emph{Liouville number}, \pageref{eq:liouville}
\item \emph{local lemma}, \pageref{lem:conditioning}, \pageref{lem:local}
\item \emph{locally constant function}, \pageref{eq:cylinder-k}
\item \emph{long path property}, \pageref{def:long-paths}
\indexspace
\item \emph{overlap}, \pageref{eq:overlap}
\item \emph{permutation}, \pageref{lem:conditioning}
\item \emph{prescribed measure}, \pageref{thm:measures}, \pageref{sec:measures}
\item \emph{prescribed word}, \pageref{lem:codes}
\item \emph{product trace}, \pageref{ex:products}, \pageref{lem:transport}
\indexspace
\item \emph{rational group ring}, \pageref{eq:walsh-operator}
\item \emph{regular representation}, \pageref{eq:regular}
\item \emph{restricted direct sum}, \pageref{lem:transport}
\indexspace
\item \emph{semidirect product}, \pageref{eq:group}
\item \emph{signed area}, \pageref{eq:area}
\item \emph{spectral cut}, \pageref{lem:cut}
\item \emph{spectral gap}, \pageref{prop:gap}, \pageref{eq:binary-constants}
\item \emph{support size}, \pageref{eq:sharp-support}, \pageref{sec:prescribed}
\indexspace
\item \emph{thin triangle}, \pageref{lem:thin}
\item \emph{trace series}, \pageref{eq:trace-series}
\item \emph{two generators}, \pageref{lem:two-generators}
\indexspace
\item \emph{vertex separation}, \pageref{prop:injection}
\item \emph{Walsh transform}, \pageref{eq:walsh-operator}
\end{theindex}


\begin{thebibliography}{HNN49}

\bibitem[BCH94]{BCH94}
Paul Baum, Alain Connes and Nigel Higson,
\emph{Classifying space for proper actions and \(K\)-theory of group
\(C^*\)-algebras}, in \emph{\(C^*\)-algebras: 1943--1993}
(Robert S.~Doran, ed.), Contemp. Math. \textbf{167},
Amer. Math. Soc., Providence, RI, 1994,
\href{https://doi.org/10.1090/conm/167/1292018}{241--291}.

\bibitem[HNN49]{HNN49}
Graham Higman, B.~H.~Neumann and Hanna Neumann,
\emph{Embedding theorems for groups}, J. London Math. Soc.
\textbf{24} (1949), no.~4,
\href{https://doi.org/10.1112/jlms/s1-24.4.247}{247--254}.


\bibitem[LPS88]{LPS88}
Alexander Lubotzky, Ralph Phillips and Peter Sarnak,
\emph{Ramanujan graphs}, Combinatorica \textbf{8} (1988),
no.~3, \href{https://doi.org/10.1007/BF02126799}{261--277}.

\bibitem[L\"uc02]{Luck02}
Wolfgang L\"uck, \emph{The relation between the Baum--Connes
conjecture and the trace conjecture}, Invent. Math. \textbf{149}
(2002), no.~1, \href{https://doi.org/10.1007/s002220200215}{123--152}.

\bibitem[Ope26]{OpenAI26}
OpenAI, \emph{An irrational-trace counterexample to reduced
Baum--Connes}, preprint, September 23, 2026,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/An-Irrational-Trace-Counterexample-to-Reduced-Baum-Connes-September-23-2026/paper.pdf}{OpenAI Math Release}.

\bibitem[Osa20]{Osa20}
Damian Osajda, \emph{Small cancellation labellings of some infinite
graphs and applications}, Acta Math. \textbf{225} (2020), no.~1,
\href{https://doi.org/10.4310/ACTA.2020.v225.n1.a3}{159--191}.

\bibitem[Yu26]{Yu26}
Guoliang Yu, \emph{Projections in reduced group \(C^*\)-algebras with
prescribed trace values in \((0,1)\)}, preprint, October 26, 2026,
\href{https://arxiv.org/abs/2610.35674v1}{arXiv:2610.35674v1}.

\end{thebibliography}
\end{document}